\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[letterpaper,hmargin=1.12in,vmargin=1.04in]{geometry}
\usepackage[hidelinks]{hyperref}
\makeatletter
\newcommand{\headingafterspace}{2mm}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-.8\linespacing\@plus-.3\linespacing}{\headingafterspace}%
  {\normalfont\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {-.8\linespacing\@plus-.3\linespacing}{\headingafterspace}%
  {\normalfont\bfseries}}
\makeatother
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Lip}{Lip}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathcal D}
\newcommand{\Lop}{\mathcal L}
\newcommand{\inner}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,d}
\newcommand{\FS}{\mathrm{FS}}
\title[The sharp K\"ahler diameter bound]{The sharp diameter bound for K\"ahler manifolds \\  with positive Ricci curvature}
\author{Ved Datar}
\author{Harish Seshadri}
\date{}
\hypersetup{pdfauthor={Ved Datar and Harish Seshadri},pdftitle={The sharp diameter bound for Kahler manifolds with positive Ricci curvature}}
\begin{document}
\begin{abstract}
We determine the optimal diameter bound for compact connected K\"ahler manifolds with a positive Ricci lower bound: If $(M,g)$ is a compact K\"ahler manifold of complex dimension $n$ with $\Ric_g \ge (n+1)g$, then $$\diam(M,g) \le C_n=2\sqrt2\arctan \sqrt{n}.$$ The proof of the inequality is inspired by Gromov’s \(\mu\)-bubble method which uses stable separating hypersurfaces with prescribed mean curvature to obtain width estimates of manifolds with positive scalar curvature. Sharpness is established by constructing solutions to a twisted K\"ahler-Einstein equation on $\CP^n$ whose diameters converge to $C_n$. 
\end{abstract}
\maketitle

\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction}

\subsection{The comparison problem}\label{sec:problem}

The classical Bonnet--Myers theorem states that a complete Riemannian $d$-manifold with $\Ric_g\ge\lambda g$, $\lambda>0$, is compact and satisfies
\begin{equation}\label{eq:myersintro}
 \diam(M,g)\le \pi\sqrt{\frac{d-1}{\lambda}}.
\end{equation}
The constant is clearly optimal, since the diameter of a round sphere of sectional curvature $\lambda/(d-1)$ realizes it. The goal of this paper is to prove the   K\"ahler analogue of the Myers-Bonnet theorem.

In the K\"ahler setting, the model space is complex projective space $\CP^n$ with a Fubini-Study metric.   Note that the Fubini--Study metric with constant holomorphic sectional curvature $2$ satisfies $\Ric_g=(n+1)g$. We denote that metric and its K\"ahler form by $g_{\FS}$ and $\omega_{\FS}$, respectively.

For $n\ge2$, $\diam (\CP^n,g_{\FS}) = \frac{\pi}{\sqrt{2}}$ is not maximal among compact K\"ahler $n$-manifolds satisfying $\Ric_g \ge (n+1)g$. In fact, the product metric $g_p$ on $n$ round $\CP^1$s of Gaussian curvature $n+1$ has $\Ric_{g_p}=(n+1)g_p$ and diameter $\pi\sqrt{\frac n{n+1}}$, which is strictly greater than
$\frac{\pi}{\sqrt{2}}$.

 Our main result establishes the actual sharp upper bound:

\begin{theorem}\label{thm:main}
Let $(M^{2n},g,J)$ be a compact  K\"ahler manifold with $\Ric_g\ge(n+1)g$. If $n\ge2$, then
\begin{equation}\label{eq:main}
 \diam(M,g) < C_n := 2\sqrt2\arctan\sqrt n.
\end{equation}
For every $n\ge2$ there exists a sequence of smooth K\"ahler metrics $g_j$ on $\CP^n$ with $\Ric_{g_j}>(n+1)g_j$, $\Vol(g_j)\to0$, and $\diam(g_j)\to C_n$.
\end{theorem}

We explain the geometrical significance of $C_n$ in \ref{sec:geometry} below. Here we recall prior results related to Theorem \ref{thm:main}. The Riemannian comparison theorem \eqref{eq:myersintro} for $\Ric_g\ge(n+1)g$ only gives
\[
 \diam(M,g)\le\pi\sqrt{\frac{2n-1}{n+1}},
\] which is strictly greater than $C_n$. A uniform improvement of this estimate was established by Liu \cite[Corollary~3]{Liu}, who proved the existence of an $\varepsilon = \varepsilon (n)>0$ for $n\ge2$ such that any compact K\"ahler $n$-manifold with $\Ric_g \ge (n+1)g$ satisfies $\diam(M,g)\le\pi\sqrt{(2n-1)/(n+1)}-\varepsilon$. His approach uses a K\"ahler version of the integrated Bochner formula to obtain more precise comparison of areas of geodesic spheres and volumes of balls.

There is also an analytical approach to the diameter problem, involving an improved Poincar\'e inequality: the first positive eigenvalue of $-\Delta$ on a compact K\"ahler manifold with $\Ric_g\ge(n+1)g$ is at least $2(n+1)$, rather than the Riemannian lower bound $2n(n+1)/(2n-1)$.  Baudoin and Munteanu \cite{BaudoinMunteanu}  used it to obtain the explicit diameter bound
\[
 \diam(M,g)\le\pi\sqrt{\frac{2n-1}{n+1}}\left(1-\frac{1}{24n}\right)
 \qquad(n\ge2).
\]

\subsection{A geometric interpretation of \texorpdfstring{$C_n$}{C\_n}}\label{sec:geometry}

Let $(M,g)$ be  a compact Riemannian $n$-manifold with $\Ric_g \ge (n-1) g$. In his theorem characterizing manifolds attaining maximal diameter, Cheng gave a different proof of the Myers-Bonnet bound. His proof involved two key ingredients: Lichnerowicz's bound
$\lambda_1 \ge n$ for the first positive eigenvalue of the nonnegative Laplacian on $M$ and
Cheng's bound for the first Dirichlet eigenvalue $\mu_1$ of geodesic balls in $M$.  The latter states that $\mu_1$ is bounded {\it above} by the first Dirichlet eigenvalue of balls of the same radius in $S^n(1)$. Given these, let $p,q$ realize the diameter
$D$ of $M$. Arguing by contradiction, suppose  that $D>\pi$ and choose $\frac{\pi}{2} < R < \min \{\frac{D}{2}, \  \pi \}$. Then the open balls $B_p=B_{R}(p)$ and $B_q=B_{R}(q)$ are
disjoint. We can extend their first Dirichlet eigenfunctions by zero and
normalize each to have integral one. Their difference will mean zero and an estimate of its Rayleigh quotient gives the first inequality below:
\[
  \lambda_1(M)\le\max\{\mu_1(B_p),\mu_1(B_q)\} \le \mu_1(B^{S^n}_R)
\]

But $\lambda_1 \ge n$ and $\mu_1(B^{S^n}_R)< \mu_1(B^{S^n}_{\frac{\pi}{2}})=n$, which together contradict the above inequality.

One can attempt to replicate this argument for K\"ahler manifolds with $\Ric\ge(n+1)g$:
one knows (again by a result of Lichnerowicz) that $\lambda_1 \ge 2(n+1)$.
If Cheng's comparison held with Fubini--Study balls, the same argument
would give $D\le 2R_n=C_n$, where the radius $R_n$ is characterized by
$\mu_1(B^{\CP^n}_{R_n})=2(n+1)$. However, this comparison fails for arbitrary
radii, as one sees by considering  the product of round projective lines
above. Nevertheless, Theorem~\ref{thm:main} shows that the two-ball
argument predicts the sharp constant.

\subsection{Diameter estimates from prescribed hypersurfaces}\label{sec:separator}

We first explain the idea of using hypersurfaces to bound distances between two fixed points in the Riemannian setting. Remove the interiors of two small disjoint geodesic balls, one
centered at each of the two points, and denote the resulting
manifold with boundary by $D$. Given a smooth function
$H_0:D\to\mathbb R$, we seek a smooth hypersurface $\Sigma$
in the interior of $D$ separating the two balls and satisfying
\[
 H_\Sigma(x)=H_0(x),\qquad x\in\Sigma,
\]
where $H_\Sigma$ denotes the mean curvature of $\Sigma$ with
respect to the unit normal pointing out of the region containing
the first ball.

We shall choose $H_0$ to be strictly greater than the outward
mean curvature of the first boundary sphere and strictly less
than the inward mean curvature of the second, the orientations
being taken with respect to the respective balls. These
inequalities ensure that the two spheres act as barriers for
the above equation. The key observation is that, if the distance
between the balls is sufficiently large, we can choose $H_0$
satisfying both barrier inequalities in such a way that every
smooth separating solution is unstable in the variational sense
explained below. This leads to a contradiction if one can show the existence ofstable hypersurfaces.  This approach is
inspired by Gromov's width estimates for manifolds of positive
scalar curvature \cite{Gromov}.

Here we describe the above process in more detail. Let $(M^{2n},g)$ be a compact Riemannian manifold with
$\Ric_g\ge(n+1)g$. Let $B_-,B_+$ be disjoint closed normal balls about the two
points $p_-,p_+$. We call the complement of their interiors a
\emph{band} and the distance $\mathcal W=\operatorname{dist}_g(B_-,B_+)$
its \emph{width}. A \emph{separator} is the smooth boundary
$\Sigma=\partial\Omega$ of a region $\Omega\subset M$ with
$B_-\subset\operatorname{int}\Omega$ and
$\overline\Omega\cap B_+=\varnothing$. Every curve from $B_-$ to
$B_+$ crosses $\Sigma$, which may have several components. Orient
$\Sigma$ by the unit normal $\nu$ pointing out of $\Omega$. Our
conventions for the shape operator and mean curvature are
\[
 A(X)=\nabla_X\nu,\qquad H=\tr A.
\]
Thus an outward oriented Euclidean sphere has positive mean curvature.

Fix a length $0<L_0<\mathcal W$ and a small number $0<\delta<L_0/2$.
Choose a smooth function $s:M\to(0,L_0)$ such that
\[
 |\nabla s|\le1,\qquad
 s=\delta\ \text{near }B_-,\qquad s=L_0-\delta\ \text{near }B_+.
\]
For example, start with the distance from a slightly enlarged first
ball, multiply by a constant less than one, add $\delta$ and truncate
at $L_0-\delta$. The strict inequality $L_0<\mathcal W$ leaves room
to smooth this function while preserving the gradient bound and both
constant values.

Let $h_0:(0,L_0)\to\R$ be a smooth function of one real variable,
to be chosen below. It assigns to each point $x\in M$ the
prescribed mean curvature $H_0(x)=h_0(s(x))$. We seek a separator
satisfying the differential equation
\[
                  H(x)=H_0(x)=h_0(s(x)),\qquad x\in\Sigma.
\]
We choose $s$ and $h_0$ in advance. The unknown is the hypersurface
$\Sigma$. Its points may have different values of $s$, so the target
curvature can vary along it. In particular, the construction of $s$
places no curvature condition on its level sets.

\paragraph{The role of stability}

The equation suggests a variational problem. We seek a region
$\Omega$ as above that minimizes the area of the separator minus
the volume of $\Omega$ weighted by $H_0$. The functional is
\[
 \mathcal E(\Omega)=\operatorname{Area}(\partial\Omega)
                         -\int_\Omega H_0\,dV_g.
\]
This is the $\mu$-bubble variational problem, with $H_0$ as the
prescribed density. Let $\Omega_t$ be a smooth variation of
$\Omega_0=\Omega$ whose boundary has velocity $f\nu$ at $t=0$.
Write $\mathcal E'(0)$ and $\mathcal E''(0)$ for the derivatives
of $\mathcal E(\Omega_t)$ there. The area and the weighted volume
have first variations
$\int_\Sigma Hf\,dA_\Sigma$ and $\int_\Sigma H_0f\,dA_\Sigma$,
respectively. Thus
\[
 \mathcal E'(0)=\int_\Sigma (H-H_0)f\,dA_\Sigma.
\]
For a smooth minimizer whose boundary avoids the two balls we can
vary $f$ freely, so $H=H_0$ along the boundary.

At a critical point we call the separator \emph{stable} if
$\mathcal E''(0)\ge0$ for every smooth $f$. Since $H-H_0=0$, only
the derivative of this difference contributes to the second
variation. The two derivatives are
\[
 \dot H=-\Delta_\Sigma f-\big(|A|^2+\Ric_g(\nu,\nu)\big)f,
 \qquad
 \dot H_0=f\,h_0'(s)\nu(s),
\]
where a dot denotes differentiation along the variation at $t=0$,
$\nu(s)=\langle\nabla s,\nu\rangle$, and $h_0'$ is the ordinary
derivative of the profile. The second formula accounts for the
change in the prescribed value as a point of the boundary moves.
Integrating $f(\dot H-\dot H_0)$ by parts on the compact hypersurface
gives the stability inequality
\[
 \int_\Sigma |\nabla_\Sigma f|^2\,dA_\Sigma\ \ge\
 \int_\Sigma \big(\Ric_g(\nu,\nu)+|A|^2+h_0'(s)\nu(s)\big)f^2\,dA_\Sigma .
\]
For $f=1$ the left side vanishes. It therefore suffices to make the
coefficient of $f^2$ on the right strictly positive at every point
of any solution, regardless of the shape of the separator.

\paragraph{Choosing the prescribed mean curvature}

Write $d=2n-1$ for the real dimension of $\Sigma$. The trace
inequality gives $|A|^2\ge H^2/d=h_0(s)^2/d$ on a solution. If
$h_0$ is decreasing, $|\nu(s)|\le1$ also gives
$h_0'(s)\nu(s)\ge h_0'(s)$. Thus the coefficient in the stability
inequality is bounded below by
\[
                  n+1+\frac{h_0(s)^2}{d}+h_0'(s).
\]
This suggests choosing $h_0$ so that the last two terms add up to a
constant. The decreasing solution with poles at $0$ and $L_0$ is
\[
 h_0(t)=\frac{\pi d}{L_0}\cot\!\left(\frac{\pi t}{L_0}\right),
 \qquad h_0'(t)+\frac{h_0(t)^2}{d}=-\frac{\pi^2d}{L_0^2}.
\]

The poles explain how to keep the boundary away from the balls.
For fixed balls, by decreasing $\delta$ we can make $h_0(\delta)$
larger than the outward mean curvature of $\partial B_-$ and
$h_0(L_0-\delta)$ smaller than the inward mean curvature of
$\partial B_+$. These are the \emph{barrier inequalities}. To see the signs,
consider moving a patch of either sphere into the band. On the
first sphere the velocity has $f>0$ and $H-H_0<0$. On the second
the normal points into $B_+$, so $f<0$ and $H-H_0>0$. Either
motion decreases the functional to first order.

Now suppose that the distance between $p_-$ and $p_+$ exceeds
$\pi\sqrt{d/(n+1)}$. Taking the balls sufficiently small, we can
arrange that
\[
             \pi\sqrt{\frac d{n+1}}<L_0<\mathcal W.
\]
The right inequality allows us to construct $s$. The left makes
$n+1-\pi^2d/L_0^2$ strictly positive, contradicting stability with
$f=1$. This calculation explains the Bonnet--Myers constant. It
leaves two issues for the proof of Theorem~\ref{thm:main}. We need
a curvature equation that detects the smaller K\"ahler constant,
and we need a smooth hypersurface on which the corresponding
stability inequality holds.

\paragraph{The K\"ahler modification}

The complex structure distinguishes one tangent direction on a real
hypersurface. The vector $T=J\nu$ is a unit tangent vector, and its
orthogonal complement $\D$ in $T\Sigma$ is a complex hyperplane.
Separate the normal curvature in the direction $T$ from the trace
in the other directions by writing
\[
 b=\langle AT,T\rangle,\qquad q=\tfrac12\tr_{\D} A,\qquad
 H=b+2q,\qquad Y=b+q.
\]
Here $\tr_{\D} A$ is the sum of $\langle Ae,e\rangle$ over a real
orthonormal basis of $\D$. Thus $Y$ counts the $T$ direction with
full weight and each direction in $\D$ with half weight.

The reason for considering $Y$ is visible on the outward oriented
geodesic spheres of $(\CP^n,g_{\FS})$. For radius $t$ put
$k=1/\sqrt2$. Denote the corresponding curvatures by a subscript
$*$. The principal curvatures in the $T$ direction and on $\D$ are
$2k\cot(2kt)$ and $k\cot(kt)$, respectively. Indeed, in the affine
chart centered at the pole, write $z=\rho u$ with $|u|=1$.
The radial distance is $t=\sqrt2\arctan\rho$. In the Fubini--Study
metric the angular length factors in the direction $iu$ and
orthogonal to the complex line through $u$ are, respectively,
$\sqrt2\rho/(1+\rho^2)$ and $\sqrt2\rho/\sqrt{1+\rho^2}$.
Their logarithmic derivatives in $t$ give the stated curvatures.
Consequently
\[
 q_*=(n-1)k\cot(kt),\qquad
 Y_*=k\big(n\cot(kt)-\tan(kt)\big).
\]
The first zero of $Y_*$ occurs at $\tan^2(kt)=n$, precisely at
the radius $R_n$ in Section~\ref{sec:geometry}. At this sphere
$H_*=q_*>0$ for $n\ge2$.

We want to join two copies of the model at this radius, reversing
the normal on the second copy. A continuous prescription that
changes sign under this reflection must vanish at the join.
The quantity $Y$ has the required zero. Near either end we would
like to retain the mean curvature prescription. We therefore
introduce a weight $a$ and a prescribed function $h$, both depending
on one real variable, and seek a separator satisfying
\[
                  Y+a(s)q=h(s).
\]
The left side equals $H$ when $a=1$ and $Y$ when $a=0$. The
stability calculation will determine how $a$ varies between these
values.

Suppose now that $d_g(p_-,p_+)>C_n$. Choose the balls, $L_0$ and
$s$ as before, this time with $C_n<L_0<\mathcal W$. To move the
zero of the model curvature to $L_0/2$, rescale the metric by
setting
\[
 g_*=(L_0/C_n)^2g_{\FS},\qquad
 \Ric_{g_*}=\kappa g_*,\qquad
 \kappa=(n+1)\frac{C_n^2}{L_0^2}<n+1.
\]
From now on $Y_*(t)$ and $q_*(t)$ refer to spheres of radius $t$ in
this rescaled metric. On $0<t\le L_0/2$ take $a$ tending to one
at zero, with $a(L_0/2)=0$, and set
$h(t)=Y_*(t)+a(t)q_*(t)$. Extend $a$ evenly and $h$ oddly about
$L_0/2$. Thus $h$ vanishes at the midpoint and tends to
$+\infty$ and $-\infty$ at the two ends. The latter property will
again give the barriers. The quantity $n+1-\kappa$ plays the role
of $n+1-\pi^2d/L_0^2$ in the mean curvature calculation.

\paragraph{Stability for the modified equation}

We need a formulation of stability that makes sense without a
minimizing functional. Let $\mathcal F=Y+a(s)q-h(s)$ be the
difference between the two sides of the equation. For a function
$f$ on $\Sigma$, write $\Lop f$ for the derivative of $\mathcal F$
when $\Sigma$ moves with normal velocity $f\nu$. We shall use the
existence of a smooth positive function $N$ on $\Sigma$ such that
\[
                         \Lop N\ge0.
\]
We call $N$ a \emph{lapse}. Geometrically it is the speed of a
normal variation that moves every point in the chosen normal
direction and for which the first derivative of $\mathcal F$ is
everywhere nonnegative.

To relate this condition to the preceding calculation, take $a=1$
and $h=h_0$. Then $\Lop f=\dot H-\dot H_0$ and
$\mathcal E''(0)=\int_\Sigma f\Lop f\,dA_\Sigma$. On a compact stable
separator the first eigenvalue of this self-adjoint operator on
each component is nonnegative. Its positive first eigenfunction
provides the required lapse. For variable $a$ the linearization
need not be self-adjoint. We will obtain $N$ directly from a
geometric variation.

Here is how the lapse leads to a contradiction. The individual
variations of $b$ and $q$ involve the sectional curvature of the
plane spanned by $\nu$ and $J\nu$, for which we have assumed no separate bound.
In Section~\ref{sec:variation} we use the parallelism of $J$ to
express this curvature in terms of the Ricci tensor, the shape
operator and a tangential divergence. We then integrate
$\Lop N/N$ with respect to the measure
\[
                        d\mu=\frac{dA_\Sigma}{N}.
\]
The derivative of the weight $1/N$ in the integration by parts
allows us to combine the mixed components of $A$ and the derivatives
of $\log N$ into squares.

After estimating these squares and using $Y=h-aq$, the comparison
depends on just two unknown scalars at each point, the half-trace
$q$ and the normal derivative $\theta=\nu(s)$. On a model sphere
with $s$ equal to the radial distance one has $q=q_*$ and $\theta=1$.
In Section~\ref{sec:coeff} we choose $a$ so that the quadratic
expression in $q$ has its minimum at $q_*$ when $\theta=1$ on the
first half of the interval. Away from the midpoint we then prove the lower bound
$n+1-\kappa$ for the comparison expression for every $q$ and
every $|\theta|\le1$. Since this bound is positive, we can smooth
$a,h$ and make $a$ positive even at the midpoint while retaining
a lower bound $c_0>0$ on the range of $s$. A compact separator in
$M$ solving the modified equation and admitting a positive lapse
would therefore satisfy
\[
 0\le\int_\Sigma\frac{\Lop N}{N}\,d\mu
          \le -c_0\int_\Sigma d\mu<0.
\]
It remains to obtain a hypersurface to which we can apply this
calculation.

\paragraph{The hypersurface used in the proof}

For the modified prescription the area and volume functional above
no longer gives the desired equation. We construct a graph whose
vertical translations supply a positive lapse. To keep the ambient
manifold K\"ahler we add a flat complex cylinder, forming
\[
 \widehat M=M\times(\R\times S^1).
\]
Write $\ell$ for height in $\R$ and $y$ for arclength on the circle
of circumference one, with $J\partial_\ell=\partial_y$. For a
function $u:M\to\R$ consider the compact hypersurface
\[
 \Sigma_u=\{(x,u(x),y): x\in M,\ y\in S^1\},\qquad
 \nu=\frac{\nabla u-\partial_\ell}{\sqrt{1+|\nabla u|^2}}.
\]
We compute $Y,q$ on this graph with the indicated downward normal.
The functions $s$, $a(s)$ and $h(s)$ still depend only on $x\in M$.

For $0<\varepsilon\le1$ we solve for a height $u_\varepsilon$ whose
graph satisfies
\[
             Y+a(s)q=h(s)+\varepsilon u_\varepsilon.
\]
The added term is a capillarity regularization, analogous to the
one used by Schoen and Yau for Jang's equation \cite{SchoenYau}.
It makes the absolute height enter the equation. Translating a
graph by a constant $c$ leaves its curvature unchanged and changes
the right side by $\varepsilon c$. This gives both a height estimate
and a way to force the graph to pass between the balls.

For example, on a small normal ball about $p_-$ take a fixed radial
function $\varphi$ tending to $+\infty$ at the boundary whose graph
has bounded $Y+aq$. For $h$ sufficiently large there,
$\varphi-1/\varepsilon$ is an upper barrier. On the other ball use
$1/\varepsilon-\varphi$ as a lower barrier. On smaller fixed balls,
again denoted by $B_-,B_+$, we obtain
\[
 u_\varepsilon\le-1/\varepsilon+C\quad\text{on }B_-,
 \qquad
 u_\varepsilon\ge 1/\varepsilon-C\quad\text{on }B_+,
\]
with $C$ independent of $\varepsilon$. For small $\varepsilon$
the two balls at height zero thus lie on opposite sides of the graph.
A regular intermediate level in $M$ would separate the balls, but
the stability inequality we need holds on the graph itself.

To see this, translate the graph downwards at unit speed. The
normal component of the translating field is the positive function
\[
 N=\langle-\partial_\ell,\nu\rangle
      =(1+|\nabla u_\varepsilon|^2)^{-1/2}.
\]
The full derivative of $\mathcal F=Y+aq-h$ under this translation
is zero. The normal part $N\nu$ contributes $\Lop N$. Write
$-\partial_\ell^\top$ for the tangential projection of the
translating field. To compute its contribution, observe that $\mathcal F=\varepsilon\ell$ along the original graph.
Its derivative in that tangential direction is therefore
$-\varepsilon|\partial_\ell^\top|^2$. Adding the two contributions
gives
\[
 0=\Lop N-\varepsilon|\partial_\ell^\top|^2,\qquad
 \Lop N=\varepsilon(1-N^2)\ge0.
\]
This supplies the lapse directly from the equation.

\paragraph{How stability contradicts separation on the graph}

The height must change by at least $2/\varepsilon-2C$ between
the two fixed balls. We measure the resulting transition by the Dirichlet energy
of $u_\varepsilon$ on the part of $M$ where
$|\varepsilon u_\varepsilon|$ is small. The same energy occurs in
the measure used in the stability calculation. Indeed, the area
element of the graph is $N^{-1}dV_g\,dy$, so
\[
 d\mu=N^{-1}dA_\Sigma=(1+|\nabla u_\varepsilon|^2)\,dV_g\,dy.
\]

There are two changes in the comparison when we pass to the product.
The flat factor contributes no Ricci curvature, and $\D$ has one
additional complex dimension. Where $|\nabla u_\varepsilon|$ is
large, the normal lies almost entirely in $TM$. In this same region
the trace of the shape operator on the extra complex line can be
estimated using derivatives of $\log N$ and the curvature $b$.
Section~\ref{sec:lapse} shows how the squares in the integrated
identity and the strict lower bound in the comparison absorb these
errors. Restricting to a strip
$|\varepsilon u_\varepsilon|\le\tau$ with $\tau>0$ small also
keeps the change in the prescribed curvature small.

Choose a smooth cutoff $\chi_0:\R\to[0,1]$ supported in
$[-\tau,\tau]$ and equal to one on $[-\tau/2,\tau/2]$. On the
graph put $\chi=\chi_0(\varepsilon\ell)$. Applying the comparison
with weight $\chi^2$ bounds the integral of $\chi^2\,d\mu$ on the
steep part of the graph by contributions from the bounded-gradient
part and from $\int_\Sigma|\nabla_\Sigma\chi|^2\,d\mu$. The first
is bounded by a constant times $\Vol_g(M)$. For the second, height
has intrinsic gradient of norm at most one, so
$|\nabla_\Sigma\chi|\le C\varepsilon$, while the graph equation
gives $|\nabla u_\varepsilon|\le C/\varepsilon$. Together these
estimates give
\[
               \int_{\Sigma_{u_\varepsilon}}\chi^2\,d\mu\le C
\]
uniformly in $\varepsilon$.

On the other hand, truncate $\varepsilon u_\varepsilon$ to
$[-\tau/2,\tau/2]$ and call the resulting function on $M$
$v_\varepsilon$. For $\tau<1$ and small $\varepsilon$ it takes
the two distinct endpoint values on $B_-$ and $B_+$. These balls
have fixed positive volume, so $v_\varepsilon$ stays a fixed
positive $L^2$ distance from the constants. The Poincar\'e
inequality gives a positive lower bound for its Dirichlet energy.
Almost everywhere that its gradient is nonzero we have
$\nabla v_\varepsilon=\varepsilon\nabla u_\varepsilon$ and
$\chi=1$. Since the circle has length one, we obtain
\[
 0<c\le\int_M|\nabla v_\varepsilon|^2\,dV_g
 \le\varepsilon^2\int_{\Sigma_{u_\varepsilon}}\chi^2\,d\mu
 \le C\varepsilon^2.
\]
Letting $\varepsilon$ tend to zero rules out
$d_g(p_-,p_+)>C_n$. The argument requires no passage to a limiting
hypersurface in $M$.

\paragraph{Organization of the proof}

Sections~\ref{sec:variation} and~\ref{sec:coeff} establish the
variation identities and construct the comparison functions.
Sections~\ref{sec:graphs}--\ref{sec:contradiction} construct the
graphs and prove $\diam(M,g)\le C_n$.

Section~\ref{sec:nonattainment} rules out equality for $n\ge2$.
If two points were at distance $C_n$, the minimizing geodesics
between them would miss an open set of initial directions at the
first point. This allows us to construct a vector field tangent to
small geodesic spheres about that point. We use its tangential
divergence to increase the comparison length and a divergence
identity on the graph to cancel the resulting first-order error in
the stability inequality.

In Section~\ref{sec:sharp} we construct metrics on $\CP^n$ for
which the distance between two coordinate points tends to $C_n$.
We solve a twisted K\"ahler--Einstein equation in shrinking
K\"ahler classes. A circle action that rotates two coordinates in
opposite directions gives a real function, its normalized
Hamiltonian, whose distribution under normalized volume is independent of the
shrinking parameter. We use this distribution and the
Monge--Amp\`ere equation to obtain a limiting distance coordinate.
Finally, heat flow gives smooth functions on $\CP^n$ with controlled
Lipschitz constants and the required difference in values at the
two points. This gives a lower bound for the length of every curve
joining them, including curves through the projective divisors.

\section{Normal variation of K\"ahler hypersurfaces}\label{sec:variation}

We derive the variation formulas for the two curvatures $q$ and
$Y$ from Section~\ref{sec:separator}. The calculation applies both
to hypersurfaces in $M$ and to the graphs in the product used
later. Let $(\widehat M,\widehat g,J)$ denote the ambient K\"ahler
manifold, with Levi-Civita connection $\widehat\nabla$. On an
oriented real hypersurface $\Sigma$ with unit normal $\nu$, write
$A(X)=\widehat\nabla_X\nu$ and $A(X,X')=\langle AX,X'\rangle$.
We use $\nabla_\Sigma$ for the intrinsic connection and gradient,
and $\Delta_\Sigma=\diver_\Sigma\nabla_\Sigma$. When the domain
is clear we omit the subscript on the gradient. A superscript
$\top$ denotes projection onto $T\Sigma$.

Set $T=J\nu$ and $\D=\{\nu,T\}^\perp$. Relative to the orthogonal
splitting $T\Sigma=\R T\oplus\D$, write
\[
 A=\begin{pmatrix}b&v^*\\ v&B\end{pmatrix},
 \qquad q=\tfrac12\tr B,\quad Y=b+q,\quad H=Y+q.
\]
Thus $b=\langle AT,T\rangle$, $v$ is the projection of $AT$ onto
$\D$, $v^*(X)=\langle v,X\rangle$, and $B$ is the projection of
$A|_\D$ onto $\D$. The endomorphism $B$ is symmetric and $\D$ is
$J$-invariant. We split $B$ into its parts commuting and
anticommuting with $J$, respectively, and introduce the vector
field $W$ by
\[
 B^+=\tfrac12(B-JBJ),\qquad B^-=\tfrac12(B+JBJ),\qquad W=Jv.
\]
We use real traces and real Hilbert--Schmidt norms. Since
$\tr B^-=0$, the entire trace of $B$ belongs to $B^+$. In
particular, if $\D$ has complex dimension $j\ge1$, then
\begin{equation}\label{eq:trace}
 |B^+|^2\ge\frac{2q^2}{j}.
\end{equation}
This follows from $\tr B^+=2q$ and the real trace inequality in dimension $2j$.

\begin{lemma}\label{lem:riccati}
Let $\Sigma_\lambda$ be a variation of $\Sigma=\Sigma_0$ with
normal velocity $N\nu$ at $\lambda=0$, where $N>0$ is smooth.
A dot denotes differentiation at $\lambda=0$ along the variation.
Put $w=\log N$. For a smooth function $f$ on $\Sigma$ let
$\nabla_\D f$ be the projection of $\nabla_\Sigma f$ onto $\D$
and put $T^2 f=T(Tf)$ and $\Delta_\D f=\Delta_\Sigma f-T^2f$.
Then
\begin{align}
 \frac{\dot q}{N}={}&bq-|B^+|^2-|v|^2
 -\frac{\Delta_\D N}{2N}-\frac32\inner{W}{\nabla w}
 -\frac12\diver_\Sigma W,\label{eq:qvar}\\
 \frac{\dot Y}{N}={}&-\Ric_{\widehat g}(\nu,\nu)-Y^2+Yq
 -|v|^2-|B^-|^2\notag\\
 &-\frac{(\Delta_\Sigma+T^2)N}{2N}
 +\frac32\inner{W}{\nabla w}+\frac12\diver_\Sigma W.\label{eq:Yvar}
\end{align}
\end{lemma}
\begin{proof}
Since $\widehat\nabla J=0$, one has $\nabla^\Sigma_XT=(JAX)^\top$. Hence $\diver_\Sigma T=0$, $\nabla^\Sigma_TT=W$, and
\[
 \tr((\nabla^\Sigma T)^2)=\tr(JBJB)=-|B^+|^2+|B^-|^2.
\]
For a tangent vector field $X$, commuting covariant derivatives
gives
\[
 \diver_\Sigma(\nabla^\Sigma_X X)=
 X(\diver_\Sigma X)+\tr((\nabla^\Sigma X)^2)+\Ric_\Sigma(X,X).
\]
Taking $X=T$ gives
\begin{equation}\label{eq:charRic}
 \Ric_\Sigma(T,T)=\diver_\Sigma W+|B^+|^2-|B^-|^2.
\end{equation}
Let $K_{\widehat g}(\nu,T)$ be the sectional curvature of the
plane spanned by $\nu,T$. The Gauss equation in the $T$ direction,
together with $\Ric_{\widehat g}(T,T)=\Ric_{\widehat g}(\nu,\nu)$,
now gives
\begin{align}
 \Ric_{\widehat g}(\nu,\nu)-K_{\widehat g}(\nu,T)
 &=\Ric_\Sigma(T,T)-bH+|AT|^2\notag\\
 &=\diver_\Sigma W+|B^+|^2-|B^-|^2-2bq+|v|^2.\label{eq:gauss}
\end{align}
Also $\diver_\Sigma T=0$ implies $\Delta_\D f=\diver_\Sigma(\nabla_\D f)$.

For a normal variation, $\widehat\nabla_{\partial_\lambda}\nu=-\nabla N$. In a moving orthonormal tangent frame with zero tangential covariant derivative in the variation direction, the normal-variation formula for $A$ is
\[
 \dot A=-\nabla_\Sigma^2 N-N(A^2+R_\nu),
 \quad R_\nu X=\widehat R(X,\nu)\nu,
\]
where a Hessian is identified with its symmetric endomorphism. Consequently $\dot H=-\Delta_\Sigma N-N(|A|^2+\Ric_{\widehat g}(\nu,\nu))$. Since $T=J\nu$ also varies, differentiating $b=\langle AT,T\rangle$
requires the tangential part of $\widehat\nabla_{\partial_\lambda}T$.
It equals $-J\nabla_\D N$, so the two occurrences of $T$ contribute
$-2\langle v,J\nabla_\D N\rangle=2\langle W,\nabla N\rangle$. Thus
\begin{align*}
 \dot b&=-\nabla_\Sigma^2N(T,T)-N(b^2+|v|^2+K_{\widehat g}(\nu,T))
             +2\inner{W}{\nabla N}\\
 &=-T^2N-N(b^2+|v|^2+K_{\widehat g}(\nu,T))+3\inner{W}{\nabla N}.
\end{align*}
Here the last equality uses $\nabla^\Sigma_TT=W$. Substituting \eqref{eq:gauss} and $|A|^2=b^2+2|v|^2+|B^+|^2+|B^-|^2$ into $\dot q=(\dot H-\dot b)/2$ gives \eqref{eq:qvar}. Subtracting \eqref{eq:qvar} from the mean-curvature evolution gives \eqref{eq:Yvar}.
\end{proof}

We now combine the two variations and integrate the divergence
terms. Let $s$ be a smooth ambient function, and let $a,h$ be smooth
functions of one real variable on an interval containing its range,
with $a>0$. We write $a,h$ also for their compositions with $s$,
and primes denote derivatives in the scalar argument. Define
\[
 \mathcal F=Y+a(s)q-h(s),\qquad
 \theta=\nu(s)=\langle\widehat\nabla s,\nu\rangle.
\]
For a normal velocity $N\nu$ the scalar $s$ changes at rate
$N\theta$. The normal linearization $\Lop N$ of $\mathcal F$ is
therefore
\[
 \Lop N=\dot Y+a\dot q+N(a'q-h')\theta .
\]
This formula holds on any hypersurface, including a graph on which
$\mathcal F$ is nonzero. The bound $|\widehat\nabla s|\le1$ will
enter only in the comparison in Section~\ref{sec:coeff}.

For $N>0$ and $w=\log N$ set
\[
 \dd\mu=N^{-1}\dd A_\Sigma,\qquad
 Z_+=W+\nabla_\D w,\qquad Z_-=\nabla_\D w-W.
\]
The weight in $\dd\mu$ is chosen so that integrating the divergence
of $W$ by parts produces a term involving $\langle W,\nabla_\D
w\rangle$. This is the cross term needed for the squares of
$Z_+$ and $Z_-$. We include a cutoff $\chi$ so that the comparison
can later be restricted to a strip of the graph.

\begin{lemma}\label{lem:weighted}
If $\Sigma$ is compact, then for every smooth function $\chi$ on $\Sigma$,
\begin{equation}\label{eq:weighted}
 \int_\Sigma\chi^2\frac{\Lop N}{N}\dd\mu
 =-\int_\Sigma\chi^2\mathcal B\dd\mu+\int_\Sigma\mathcal A_\chi\dd\mu,
\end{equation}
where
\begin{align*}
 \mathcal B={}&\Ric_{\widehat g}(\nu,\nu)+Y^2-(1+a)Yq+aq^2
       +a|B^+|^2+|B^-|^2-(a'q-h')\theta,\\
 \mathcal A_\chi={}&-\chi^2\big(a|Z_+|^2+|Z_-|^2+2|Tw|^2\big)
          +\tfrac12\chi^2\inner{\nabla_\D a}{Z_+}\\
       &+\chi\inner{\nabla_\D\chi}{aZ_++Z_-}+2\chi(T\chi)(Tw).
\end{align*}
In particular, if $a_0\le a\le1$ for some $a_0>0$, then for every $0<\gamma<1/4$ there are constants $c_1>0$ and $C_1<\infty$ depending only on $a_0,\gamma$ such that
\begin{equation}\label{eq:weightedest}
 \mathcal A_\chi\le
 \frac{\chi^2|\nabla_\D a|^2}{16(1-2\gamma)a}
 -c_1\chi^2|\nabla_\Sigma w|^2+C_1|\nabla_\Sigma\chi|^2.
\end{equation}
\end{lemma}
\begin{proof}
Insert \eqref{eq:qvar}--\eqref{eq:Yvar} into $\Lop N/N$ and
use $b=Y-q$. The terms without derivatives of $N$ or $W$ give
$-\mathcal B-(1+a)|W|^2$, since $|v|=|W|$. To combine the last
square with the derivative terms, we use the following two
integration by parts formulas, with $X$ any vector field in $\D$.
\begin{align*}
 \int_\Sigma \chi^2 a\frac{\Delta_\D N}{N}\dd\mu
 &=\int_\Sigma\big(2\chi^2 a|\nabla_\D w|^2
     -\chi^2\inner{\nabla_\D a}{\nabla_\D w}
     -2\chi a\inner{\nabla_\D\chi}{\nabla_\D w}\big)\dd\mu,\\
 \int_\Sigma\chi^2 a\diver_\Sigma X\dd\mu
 &=\int_\Sigma\big(\chi^2 a\inner{X}{\nabla_\D w}
     -\chi^2\inner{X}{\nabla_\D a}
     -2\chi a\inner{X}{\nabla_\D\chi}\big)\dd\mu.
\end{align*}
The first identity follows by integrating against $\chi^2a/N^2$, and the second against $\chi^2a/N$. The corresponding formulas with $a=1$ and with $T^2$ in place of $\Delta_\D$ (using $\diver_\Sigma T=0$) complete the verification of \eqref{eq:weighted}. For instance the horizontal terms contributed by \eqref{eq:qvar} are $-a\chi^2|W+\nabla_\D w|^2$, together with the terms containing derivatives of $a$ and $\chi$ shown above.

For the estimate \eqref{eq:weightedest} we keep part of each
negative square to control the derivatives of the lapse on the
graph. More precisely, use $(1-2\gamma)a\chi^2|Z_+|^2$ to complete the square with $\tfrac12\chi^2\inner{\nabla_\D a}{Z_+}$. Use $\gamma a\chi^2|Z_+|^2$ and half of each of the other two negative squares to absorb the terms containing $\nabla\chi$ by Young's inequality. The remaining negative terms dominate $c_1\chi^2|\nabla w|^2$, since $\nabla_\D w=(Z_++Z_-)/2$ and $a\ge a_0$. This proves the estimate.
\end{proof}

\section{The sharp comparison coefficients}\label{sec:coeff}

We first carry out the comparison for a compact hypersurface in
$M^{2n}$ satisfying $Y+aq=h$. Suppose $n\ge2$,
$\Ric_g\ge(n+1)g$ and $|\nabla s|\le1$. For this calculation the
complex dimension of $\D$ is $m=n-1$. Put $c=1+1/m=n/(n-1)$.

Take $\chi=1$ in Lemma~\ref{lem:weighted}. Completing the entire
$Z_+$ square gives
\[
 -a|Z_+|^2+\tfrac12\langle\nabla_\D a,Z_+\rangle
 =-a\left|Z_+-\frac{\nabla_\D a}{4a}\right|^2
                       +\frac{|\nabla_\D a|^2}{16a}.
\]
The last numerator is at most $(a')^2(1-\theta^2)$ since
$\theta=\nu(s)$ and $|\nabla s|\le1$. In $\mathcal B$ we substitute
$Y=h-aq$, use $|B^+|^2\ge2q^2/m$ and discard $|B^-|^2$. In
particular the quadratic terms in the curvatures give
\[
 Y^2-(1+a)Yq+aq^2+\frac{2a}{m}q^2
       =h^2-(3a+1)hq+2a(a+c)q^2.
\]
Combining these estimates in \eqref{eq:weighted}, we obtain
\[
 \int_\Sigma\frac{\Lop N}{N}\dd\mu
       \le-\int_\Sigma\mathcal P(q,\theta)\dd\mu,
\]
where, at each fixed value of $s$, the comparison polynomial is
\begin{equation}\label{eq:poly}
\begin{split}
 \mathcal P(q,\theta)={}&(n+1)+h^2-(3a+1)hq+2a(a+c)q^2\\
 &-(a'q-h')\theta-\frac{(a')^2}{16a}(1-\theta^2).
\end{split}
\end{equation}
Thus if $\mathcal P$ is strictly positive for every possible
$q$ and $\theta$, the hypersurface cannot admit a positive lapse
with $\Lop N\ge0$. The value of $q$ is unrestricted, and all we
know about $\theta$ is that $|\theta|\le1$. We now choose the two
functions $a,h$ so that the desired positivity holds on an interval
whose length can be arbitrarily close to $C_n$ from above.
Section~\ref{sec:lapse} explains how to recover the trace estimate
with $m=n-1$ on the steep part of a graph in the product.

\begin{proposition}\label{prop:coeff}
Let $0<\kappa<n+1$ and put
\[
 k=\sqrt{\frac{\kappa}{2(n+1)}},\qquad R_\kappa=k^{-1}\arctan\sqrt n.
\]
There exist functions $a,h$ of class $C^1$ on $(0,2R_\kappa)$, smooth away from $R_\kappa$, with $0<a<1$ away from $R_\kappa$, such that $a=a'=h=0$ and $h'=-\kappa$ at $R_\kappa$, and
\[
 \lim_{s\downarrow0}h(s)=+\infty,\qquad
 \lim_{s\uparrow2R_\kappa}h(s)=-\infty.
\]
Away from the midpoint, the polynomial \eqref{eq:poly} satisfies
\begin{equation}\label{eq:strictpoly}
 \mathcal P(q,\theta)\ge n+1-\kappa
 \quad(q\in\R,\ -1\le\theta\le1).
\end{equation}
Moreover, on any compact subinterval $I\subset(0,2R_\kappa)$, one can approximate these functions arbitrarily closely in $C^1(I)$ by smooth functions, still denoted by $a,h$, satisfying
\begin{equation}\label{eq:smoothedpoly}
 0<a_0\le a\le1,\qquad \mathcal P(q,\theta)\ge c_0>0
\end{equation}
for all $s\in I$, $q\in\R$, and $|\theta|\le1$.
\end{proposition}
\begin{proof}
The parameter $\kappa$ is the Einstein constant of the rescaled
Fubini--Study metric $g_*=\frac{n+1}{\kappa}g_{\FS}$. In this
metric the radius at which $Y_*$ vanishes is $R_\kappa$, so
$2R_\kappa=\sqrt{(n+1)/\kappa}\,C_n$. The sphere curvatures
computed in Section~\ref{sec:separator}, after rescaling, take the
following form on $0<s<R_\kappa$.
\[
 Q=k\cot(ks),\qquad q_*=mQ,\qquad Y_*=nQ-\frac{k^2}{Q}.
\]
The functions obey the two-component system
\begin{equation}\label{eq:model}
 q_*'=q_*\big(Y_*-(1+2/m)q_*\big),\qquad
 Y_*'=-\kappa-Y_*^2+Y_*q_*.
\end{equation}
For example $Q'=-Q^2-k^2$, and substitution in both equations gives \eqref{eq:model}. Also $Y_*(R_\kappa)=0$. We choose $a$ and $h$ by
\begin{equation}\label{eq:aode}
 a'=a(a+4c-1)q_*-(3a+1)Y_*,\qquad a(R_\kappa)=0,\qquad
 h=Y_*+aq_*.
\end{equation}
To see why this choice is forced by the model, first restrict
to the line $\theta=1$. If the leading $n+1$ in \eqref{eq:poly} is replaced by $\kappa$, then \eqref{eq:model} makes the polynomial vanish at $(q_*,1)$ whenever $h=Y_*+aq_*$. For this to be a lower bound on the entire line $\theta=1$, its derivative in $q$ must vanish there as well. The equation for $a$ in \eqref{eq:aode} is precisely this condition. The terminal value $a(R_\kappa)=0$ makes $h$ vanish where $Y_*$ vanishes, allowing two copies of the model to be joined.

It remains to control the possible decrease of $\mathcal P$
when $\theta$ moves away from one. In particular we must bound
$(a')^2/a$, since the last term of \eqref{eq:poly} is then
nonpositive and $a$ vanishes at the midpoint. Introduce $x=\tan^2(ks)\in(0,n)$, so that $x'=2Qx(1+x)$, $Y_*=(n-x)Q$, and
\begin{equation}\label{eq:xode}
 2x(1+x)a_x=ma^2+(1+3x)a+x-n,\qquad a(n)=0.
\end{equation}
Let $r(x)$ denote the positive root of the quadratic on the right of \eqref{eq:xode} for $0<x<n$. One has $0<r(x)<1$, $r(n)=0$, and $r_x<0$, the latter following by implicit differentiation. The solution exists near $n$ and
\begin{equation}\label{eq:terminal}
 a(x)=\frac{(n-x)^2}{4n(n+1)}+O((n-x)^3),\qquad x\uparrow n,
\end{equation}
by evaluating \eqref{eq:xode} and its first derivative at the terminal point. Thus $0<a<r$ for $x<n$ close to $n$. At a zero of $a$ in the open interval we have $a_x<0$, and at a zero of $r-a$ we have $(r-a)_x=r_x<0$. Neither crossing is possible on continuation backwards from $n$. Consequently $0<a<r<1$ everywhere on $(0,n)$, by continuation of the bounded solution on compact interior subintervals. It follows that $a_x<0$. Its limit as $x\downarrow0$ is one, since otherwise \eqref{eq:xode} would give $a_x\le-\mathrm{const}/x$ near zero, contradicting boundedness.

Set
\[
 p=n-x-(1+3x)a-ma^2>0,\quad L=n+x+ma,\quad C=1+3x+2ma.
\]
We claim
\begin{equation}\label{eq:odebound}
 p^2\le4a(1+x)L.
\end{equation}
To prove this, let $E=p^2-4a(1+x)L$. By \eqref{eq:terminal}, $p=n-x+O((n-x)^2)$ and $E=-(n-x)^2+O((n-x)^3)<0$ near $n$. Also $a_x=-p/(2x(1+x))$ and $p_x=-(1+3a)+Cp/(2x(1+x))$. At an interior zero of $E$ these identities give
\begin{equation}\label{eq:crossing}
 E_x=\frac{2p}{x}(n+2ma-3ax)
       +4a\left[\frac CxL-(n+1+2x+ma)\right]>0.
\end{equation}
For the sign in the first term, use $p\ge0$ to bound $3ax\le n-x-a-ma^2$, so that $n+2ma-3ax\ge x+(2m+1)a+ma^2$. The bracket in the second term is at least $2n+x+2ma-1>0$ because $C/x\ge3$. As $E$ is negative near $n$, the positive derivative at each interior zero excludes a nonnegative value earlier on the interval. This proves \eqref{eq:odebound}.

Let $\mathcal P_\kappa$ be \eqref{eq:poly} with the leading $n+1$ replaced by $\kappa$. By \eqref{eq:model} and \eqref{eq:aode}, the value and the $q$-derivative of $\mathcal P_\kappa(q,1)$ vanish at $q=q_*$. Thus
\begin{equation}\label{eq:atone}
 \mathcal P_\kappa(q,1)=2a(a+c)(q-q_*)^2.
\end{equation}
For general $\theta$, complete the square in $q$ using \eqref{eq:atone}. The result is
\begin{equation}\label{eq:minpoly}
 \min_{q\in\R}\mathcal P_\kappa(q,\theta)
 =(1-\theta)\left[S-(a')^2\left(\frac{1-\theta}{8a(a+c)}
                               +\frac{1+\theta}{16a}\right)\right],
\end{equation}
where $S=a'q_*-h'=-Y_*'-aq_*'$. Directly from the model functions,
\[
 S=Q^2(1+x)(n+x+ma),\qquad a'=-Qp.
\]
Consequently \eqref{eq:odebound} implies $(a')^2\le4aS$. Since $a+c>1$, the coefficient in parentheses in \eqref{eq:minpoly} is at most $1/(4a)$ for every $-1\le\theta\le1$. This proves $\mathcal P_\kappa\ge0$ and hence \eqref{eq:strictpoly} on the first half-interval.

Reflect $a$ evenly and $h$ oddly across $R_\kappa$. The reflected polynomial is obtained from the original one by replacing $q$ by $-q$, so the estimate is preserved. At the midpoint the model has $a=a'=h=0$ and $h'=-\kappa$. In fact \eqref{eq:terminal} and $x'=2Qx(1+x)$ give
\[
 a(s)=\frac\kappa2(s-R_\kappa)^2+O(|s-R_\kappa|^3).
\]
The asserted $C^1$ regularity, the blow-up at the two ends, and the bound
\begin{equation}\label{eq:vanishing}
 |h|+|a'|\le C_I\sqrt a
\end{equation}
on any compact subinterval follow.

To obtain smooth positive coefficients we must keep the lower
bound uniform in $q$, even near the zero of $a$. We do this by
estimating the minimum in $q$ before smoothing. First replace $a$ by $a_\delta=(1-\delta)a+\delta$. For any positive $a$, the minimum of \eqref{eq:poly} in $q$ is
\begin{equation}\label{eq:minsmooth}
 (n+1)+h^2+h'\theta-\frac{[(3a+1)h+a'\theta]^2}{8a(a+c)}
                    -\frac{(a')^2(1-\theta^2)}{16a}.
\end{equation}
Where $a>0$, \eqref{eq:vanishing} shows that the change in the numerator of the first negative term is $O_I(\delta a)$ uniformly in $\theta$, while the denominator increases. The second negative term cannot decrease because $(a_\delta')^2/a_\delta\le(a')^2/a$. Thus \eqref{eq:minsmooth} decreases by at most $O_I(\delta)$, uniformly. At the midpoint the minimum for $a_\delta$ is $n+1-\kappa\theta$. Take $\delta$ small enough that a positive margin remains. On the compact interval $I$ the new coefficient is strictly between zero and one, with a positive lower bound, so a sufficiently small smooth $C^1$ approximation of both functions preserves the positive margin in \eqref{eq:minsmooth}. This yields \eqref{eq:smoothedpoly}.
\end{proof}

\section{The regularized graph equation}\label{sec:graphs}

The calculation in Section~\ref{sec:coeff} gives an obstruction
to a compact stable separator in $M$. To turn it into a distance
bound we need a construction that supplies both separation and a
positive lapse. We first construct the graphs and prove the height
bounds that express separation. In Section~\ref{sec:lapse} we
obtain the lapse and apply the comparison to the graphs.

Let $(M^{2n},g,J)$ be compact, connected and K\"ahler, with
$\Ric_g\ge(n+1)g$ and $n\ge2$. Suppose for a contradiction that
$d_g(p_-,p_+)>C_n$. As $\kappa$ increases to $n+1$, the length
$2R_\kappa$ decreases to $C_n$. Choose $0<\kappa<n+1$ so that
\begin{equation}\label{eq:separation}
 d_g(p_-,p_+)>2R_\kappa=\sqrt{\frac{n+1}{\kappa}}\,C_n.
\end{equation}
Fix a small closed normal ball about each point so that their
mutual distance still exceeds $2R_\kappa$. For any sufficiently
small $\delta>0$ choose $s:M\to(0,2R_\kappa)$ smooth with
$|\nabla s|\le1$, equal to $\delta$ near the first ball and to
$2R_\kappa-\delta$ near the second. Here are details of the smoothing
used in Section~\ref{sec:separator}. Start from the distance to a
closed neighborhood of the first ball still at distance greater
than $2R_\kappa$ from the second. Multiply by a constant slightly
less than one, add $\delta$ and truncate at $2R_\kappa-\delta$.
The resulting function is constant on neighborhoods of both balls.
On sufficiently small coordinate charts the metric is arbitrarily
close to a constant metric. Local convolutions therefore increase
the Lipschitz constant by arbitrarily little. Patch them by a fixed
partition of unity. The terms containing derivatives of the partition
tend uniformly to zero, since these derivatives sum to zero and
each convolution converges uniformly to the original function.
Using small convolution radii also preserves both constant values
on the balls.

We will choose $\delta$ after fixing the balls, so that the two
values of $h(s)$ satisfy the strict barrier inequalities in
Lemma~\ref{lem:barriers}. We then approximate $a,h$ by the smooth
functions of Proposition~\ref{prop:coeff} on a compact interval
containing $s(M)$ in its interior. The approximation can preserve
the strict inequalities. All these choices are independent of the
regularization parameter $\varepsilon$.

Consider $\widehat M=M\times(\R\times S^1)$ with the product
metric $\widehat g=g+d\ell^2+dy^2$ and the product complex
structure given on the flat factor by $J\partial_\ell=\partial_y$.
The circle has circumference one. Extend $s,a,h$ by pullback from
$M$. For $u:M\to\R$ write
\[
 \Sigma_u=\{(x,u(x),y):x\in M,\ y\in S^1\},\qquad
 G=|\nabla u|,\quad P=\sqrt{1+G^2},\quad
 \nu=\frac{\nabla u-\partial_\ell}{P}.
\]
Here $G$ measures the slope in the base metric and $P$ is the area
factor of the graph over $M\times S^1$. We take the curvatures of
Section~\ref{sec:variation} with respect to the downward normal
$\nu$. The graph has real dimension $2n+1$, so its distribution
$\D$ has complex dimension $n$. For $0<\varepsilon\le1$ we seek
a height $u$ satisfying
\begin{equation}\label{eq:graphcurv}
 Y+a(s)q=h(s)+\varepsilon u.
\end{equation}
In local coordinates $x^i$ on $M$ write $u_i=\partial_i u$,
$u^i=g^{ij}u_j$ and $u_{ij}=(\nabla^2_g u)_{ij}$. A tangent
vector to $M$ lifts to the graph by adding its derivative of $u$
times $\partial_\ell$. In this lifted frame the metric and the
second fundamental form have components $g_{ij}+u_i u_j$ and
$u_{ij}/P$, respectively. The circle direction $\partial_y$ is in
the kernel of the second fundamental form. Tracing with the inverse
induced metric and evaluating on $T=J\nu$ give, respectively,
\[
 H=\frac1P\left(g^{ij}-\frac{u^iu^j}{P^2}\right)u_{ij},\qquad
 b=\frac{\nabla^2u(J\nabla u,J\nabla u)}{P^3}.
\]
As $Y+aq=(1+a)H/2+(1-a)b/2$, equation \eqref{eq:graphcurv} is equivalent to
\begin{equation}\label{eq:pde}
 \frac1P C^{ij}(x,\nabla u)u_{ij}=h(s)+\varepsilon u,
\end{equation}
where the coefficient tensor $C$ is given by
\begin{equation}\label{eq:C}
 C^{ij}=\frac{1+a}{2}\left(g^{ij}-\frac{u^iu^j}{P^2}\right)
       +\frac{1-a}{2}\frac{(J\nabla u)^i(J\nabla u)^j}{P^2}.
\end{equation}
In particular $C^{ij}$ is positive definite for finite $G$, and as quadratic forms on covectors,
\begin{equation}\label{eq:elliptic}
 \frac{1}{2P^2}g^{-1}\le C\le g^{-1}.
\end{equation}

The lower ellipticity bound deteriorates as the slope grows.
We therefore need a bound on $G$ for each fixed $\varepsilon$ to
solve the equation. The rate of growth of that bound as
$\varepsilon\downarrow0$ will also control the derivatives of a
cutoff in Section~\ref{sec:contradiction}. In estimates below a
scalar $C$ denotes a positive constant which may change from one
line to the next. We write $C^{ij}$ for the coefficient tensor.

\begin{lemma}\label{lem:solvability}
For each $0<\varepsilon\le1$, equation \eqref{eq:pde} admits a smooth solution $u=u_\varepsilon$. There is a constant $C_*$ independent of $\varepsilon$ such that
\begin{equation}\label{eq:C1}
 \|u\|_\infty\le\varepsilon^{-1}\|h\|_\infty,\qquad
 \|\nabla u\|_\infty\le C_*\varepsilon^{-1}.
\end{equation}
\end{lemma}
\begin{proof}
At a maximum of $u$, ellipticity gives
$h+\varepsilon u\le0$, and at a minimum it gives the reverse
inequality. These give the first estimate. For the gradient estimate, let $x_0$ be a maximum point of $G^2$. If $G(x_0)=0$, there is nothing to prove. Otherwise $\nabla^2u(\nabla u,\cdot)=0$ at $x_0$. Differentiate the equation $C^{ij}u_{ij}=P(h+\varepsilon u)$ along $\nabla u$. At $x_0$ the derivative of $P$ and the derivative of $C^{ij}$ through its gradient argument vanish. The remaining derivative of $C^{ij}$ is bounded by $C G$ in norm, since $\nabla g=\nabla J=0$ and the derivative of $a$ is bounded. Commuting third derivatives of $u$ gives an error bounded by $C G^2$, since the curvature of the fixed compact manifold is bounded and \eqref{eq:elliptic} holds. Using $\tfrac12C^{ij}(G^2)_{ij}\le0$ at $x_0$, we obtain
\[
 0\ge C^{ij}u_{ik}u_j{}^k+\varepsilon PG^2
      -P|\nabla h|G-CG|\nabla^2u|-CG^2.
\]
The restriction of $C^{ij}$ to covectors perpendicular to $\nabla u$ is bounded below by $g^{-1}/2$, by \eqref{eq:C}. The Hessian annihilates $\nabla u$ at $x_0$, so $C^{ij}u_{ik}u_j{}^k\ge|\nabla^2u|^2/2$. Absorbing the mixed Hessian term gives $\varepsilon PG^2\le C(PG+G^2)\le C'PG$. This proves the desired gradient estimate.

For existence, replace $h$ by $th$ for $0\le t\le1$, with the solution $u=0$ at $t=0$. The preceding estimates apply uniformly along this path for fixed $\varepsilon$. Openness follows from invertibility of the linearized uniformly elliptic operator on the compact manifold, whose zeroth-order coefficient is $-\varepsilon$, by the maximum principle and linear elliptic theory. For closedness, in a fixed finite coordinate cover the $C^1$ bounds imply uniform ellipticity and bounded smooth coefficients on the relevant compact range of $(x,u,Du)$. The interior gradient H\"older estimate for quasilinear equations of general form \cite[Theorem~13.6]{GT} therefore gives a uniform $C^{1,\alpha}$ bound for fixed $\varepsilon$. The hypotheses of this estimate hold because the leading coefficients in local coordinates are smooth in $(x,u,Du)$, with uniformly bounded first derivatives on this range, and the lower-order term (including the connection terms in the Hessian) is bounded there. Schauder estimates give uniform $C^{2,\alpha}$ bounds and higher-order estimates by bootstrapping. Compactness and the continuity method now give a smooth solution at $t=1$.
\end{proof}

To force the graph to cross the height-zero slice, we compare
$u_\varepsilon$ on each ball with a function that diverges at its
boundary. This removes the need for boundary values of
$u_\varepsilon$ on the spheres. The following estimates hold on
smaller concentric balls.

\begin{lemma}\label{lem:barriers}
The choices in \eqref{eq:separation} can be made so that there are fixed positive-volume balls $B_-,B_+\subset M$ and a constant $C$ independent of $\varepsilon$ satisfying
\begin{equation}\label{eq:barrierbounds}
 u_\varepsilon\big|_{B_-}\le-\varepsilon^{-1}+C,\qquad
 u_\varepsilon\big|_{B_+}\ge\varepsilon^{-1}-C.
\end{equation}
\end{lemma}
\begin{proof}
In a small fixed normal ball of radius $r_0$ on which $s$ is constant, let $r$ be distance from its center and use the function $\varphi=-\log(1-r^2/r_0^2)$. The curvature expression on the left of \eqref{eq:pde} at $u=\varphi$ is bounded uniformly on this ball independently of $a\in[0,1]$. To see this, the radial contribution is a bounded multiple of $\varphi''/(1+|\varphi'|^2)^{3/2}$. The tangential contributions are bounded in magnitude by a multiple of $|\varphi'|\,|\nabla^2 r|/\sqrt{1+|\varphi'|^2}$. Both expressions are bounded near $r_0$. Near the center boundedness follows from $\varphi'=O(r)$ and $|\nabla^2r|=O(1/r)$. The function itself is smooth at the center.

Write $\mathcal Q[u]$ for the left side of \eqref{eq:pde}.
It depends only on derivatives of $u$, and $\mathcal Q[-u]=
-\mathcal Q[u]$. Let $K$ bound $|\mathcal Q[\varphi]|$ on both
balls. On the first ball choose $h(s)>K+2$ and set
$u^+=-\varepsilon^{-1}+\varphi$. Then
\[
 \mathcal Q[u^+]=\mathcal Q[\varphi]\le K
       <h(s)-1+\varepsilon\varphi=h(s)+\varepsilon u^+.
\]
If $u_\varepsilon-u^+$ had a positive maximum, it would occur in
the interior since $u^+$ tends to $+\infty$ at the boundary. At
that point the gradients would agree and
$\nabla^2 u_\varepsilon\le\nabla^2u^+$. Ellipticity would give
\[
 h(s)+\varepsilon u_\varepsilon=\mathcal Q[u_\varepsilon]
       \le\mathcal Q[u^+]<h(s)+\varepsilon u^+,
\]
a contradiction. Thus $u_\varepsilon\le u^+$. On the second ball
choose $h(s)<-K-2$. Applying the same argument to $-u_\varepsilon$
with prescribed function $-h$ gives
$u_\varepsilon\ge\varepsilon^{-1}-\varphi$. On smaller fixed balls
$\varphi$ is bounded, giving \eqref{eq:barrierbounds}. The bound
$K$ depended only on the original balls and $g$, so the two choices
of $h(s)$ are possible by the endpoint limits in
Proposition~\ref{prop:coeff}.
\end{proof}

\section{The translation lapse and the comparison estimate}\label{sec:lapse}

Fix a solution $u=u_\varepsilon$ of \eqref{eq:graphcurv} and
write $\Sigma=\Sigma_u$. The downward translation field
$-\partial_\ell$ has positive normal component
$N=\langle-\partial_\ell,\nu\rangle=P^{-1}$. As in
Section~\ref{sec:variation}, put $w=\log N$ and
$\dd\mu=N^{-1}\dd A_\Sigma$. We first check that this choice of
$N$ makes the left side of \eqref{eq:weighted} nonnegative.

\begin{lemma}\label{lem:stability}
On $\Sigma_{u_\varepsilon}$ one has
\begin{equation}\label{eq:stability}
 \Lop N=\varepsilon(1-N^2)\ge0,
\end{equation}
where $\Lop$ is the normal linearization of $\mathcal F=Y+aq-h$ (without the capillarity term).
\end{lemma}
\begin{proof}
The full derivative of $\mathcal F$ under vertical translation is zero, since the ambient data are invariant under this translation. Decompose $-\partial_\ell=N\nu-\partial_\ell^\top$. On the graph $\mathcal F=\varepsilon\ell$. Its tangential derivative in direction $-\partial_\ell^\top$ is $-\varepsilon|\partial_\ell^\top|^2$. Hence $0=\Lop N-\varepsilon|\partial_\ell^\top|^2$, proving \eqref{eq:stability}.
\end{proof}

The trace estimate required in Section~\ref{sec:coeff} has
denominator $m=n-1$. On the graph, applying \eqref{eq:trace}
directly gives only $|B^+|^2\ge 2q^2/n$. To recover the missing
factor we isolate one complex line in $\D$ and estimate its trace
separately. The error terms below become small for large $G$
relative to the terms $1$, $q^2$ and $|\nabla_\Sigma w|^2$ that
we can control in the integrated inequality.

\begin{lemma}\label{lem:extra}
At a point of the graph where $G\ge1$, one has
\begin{equation}\label{eq:improvedtrace}
 |B^+|^2\ge\frac{2q^2}{m}
 -\frac{q^2+|\nabla_\Sigma w|^2}{mG}
 -\frac{q^2+b^2}{mG^2},\qquad m=n-1.
\end{equation}
Furthermore,
\begin{equation}\label{eq:productric}
 \Ric_{\widehat g}(\nu,\nu)\ge(n+1)(1-N^2).
\end{equation}
\end{lemma}
\begin{proof}
Let $e=\nabla u/G$. The vectors
\[
 \xi=Ne+GN\partial_\ell,\qquad J\xi=NJe+GN\partial_y
\]
form an orthonormal pair spanning a complex line in $\D$. The flat circle direction satisfies $A\partial_y=0$. As $T=GNJe-N\partial_y$, the difference $J\xi-T/G$ is a multiple of $\partial_y$, so $A(J\xi,J\xi)=b/G^2$ (here $A(X,X)=\inner{AX}{X}$). Differentiation of $N=\inner{\nu}{-\partial_\ell}$ gives $\nabla_\Sigma w=-GA\xi$, since $(-\partial_\ell)^\top=-GN\xi$. Therefore the trace of $B$ on this complex line is
\[
 d=A(\xi,\xi)+A(J\xi,J\xi)=-\frac{\xi(w)}G+\frac b{G^2}.
\]
Since the line is $J$-invariant, the trace of $B^-$ on it vanishes.
Thus $B^+$ has trace $d$ there and trace $2q-d$ on the orthogonal
complex complement. Applying the trace inequality separately on the two subspaces gives
\[
 |B^+|^2\ge\frac{d^2}{2}+\frac{(2q-d)^2}{2m}
 \ge\frac{2q^2}{m}-\frac{2qd}{m}.
\]
Since $|d|\le |\nabla_\Sigma w|/G+|b|/G^2$, the inequality $2|xy|\le x^2+y^2$ applied separately to the two terms in $2|qd|/m$ proves \eqref{eq:improvedtrace}. Finally, since the base component of $\nu$ has length $G/P$ and the other factor is flat, we have $\Ric_{\widehat g}(\nu,\nu)\ge(n+1)G^2/P^2$, which is \eqref{eq:productric}.
\end{proof}

The inequalities of the last lemma recover the model comparison
where the graph is steep. To keep the difference between $Y+aq$
and $h$ small, we also restrict to a strip around height zero.
The next estimate bounds the weighted integral on the steep part
of this strip by the integral where the slope stays bounded and
a term involving the cutoff.

\begin{proposition}\label{prop:cutoff}
There exist positive constants $\tau,G_0,c_3,C_3$, independent of $\varepsilon$, such that every smooth cutoff $\chi$ on $\Sigma_{u_\varepsilon}$ supported where $|\varepsilon u_\varepsilon|\le\tau$ satisfies
\begin{equation}\label{eq:cutoff}
 0\le -c_3\int_{\{G\ge G_0\}}\chi^2\dd\mu
      +C_3\int_{\{G<G_0\}}\chi^2\dd\mu
      +C_3\int_\Sigma|\nabla_\Sigma\chi|^2\dd\mu.
\end{equation}
\end{proposition}
\begin{proof}
Let $\widetilde h=h+\varepsilon u_\varepsilon$. Equation \eqref{eq:graphcurv} gives $Y=\widetilde h-aq$ and $b=\widetilde h-(a+1)q$. For the cutoff estimate of Lemma~\ref{lem:weighted}, choose $\gamma>0$ small. Define
\begin{align*}
 \widetilde{\mathcal P}(q,\theta)={}&(n+1)+\widetilde h^2-(3a+1)\widetilde hq
       +2a(a+c)q^2-(a'q-h')\theta\\
 &-\frac{(a')^2(1-\theta^2)}{16(1-2\gamma)a}.
\end{align*}
The two occurrences of the prescription have different origins.
The value $\widetilde h$ enters when we substitute for $Y$ on the
graph. The derivative $h'$ comes from linearizing $\mathcal F$,
which contains only $h(s)$. The variation of the height has already
entered through \eqref{eq:stability}. By \eqref{eq:smoothedpoly} and the positive lower bound for $a$, there are $c_2,\eta,\tau>0$ such that, for sufficiently small fixed $\gamma$,
\begin{equation}\label{eq:coercive}
 \widetilde{\mathcal P}(q,\theta)\ge c_2+\eta q^2
 \quad\text{if } |\varepsilon u_\varepsilon|\le\tau,\quad |\theta|\le1.
\end{equation}
For precision, after subtracting $\eta q^2$ the leading coefficient remains positive uniformly. The minimum in $q$ then varies continuously with all coefficients, uniformly over the compact parameter interval and $|\theta|\le1$. Thus one can first choose $\eta$ small, then $\gamma,\tau$ small, retaining a strictly positive minimum.

By Lemma~\ref{lem:stability}, the left side of \eqref{eq:weighted} is nonnegative. Also $|\nabla_\D a|^2\le(a')^2(1-\theta^2)$. We estimate the right side of \eqref{eq:weighted} using \eqref{eq:weightedest}.

On the support of $\chi$ we have $b^2\le C(1+q^2)$ with $C$ independent of $\varepsilon$. Thus for $G\ge1$, the two graph corrections \eqref{eq:improvedtrace} and \eqref{eq:productric} give
\[
 -\chi^2\mathcal B+\mathcal A_\chi
 \le -\chi^2\big(c_2+\eta q^2+c_1|\nabla w|^2\big)
 +\frac{C}{G}\chi^2(1+q^2+|\nabla w|^2)+C_1|\nabla\chi|^2,
\]
where we used \eqref{eq:weightedest} and \eqref{eq:coercive}. All three coefficients in the first parenthesis are positive. Taking a sufficiently large fixed $G_0\ge1$ therefore gives the upper estimate $-c_3\chi^2+C_1|\nabla\chi|^2$ throughout $\{G\ge G_0\}$. This is the only place where it is necessary to separate out the region of large graph gradient.

On $\{G<G_0\}$ use only the trace bound $|B^+|^2\ge 2q^2/n$ in the graph distribution, and $\Ric_{\widehat g}(\nu,\nu)\ge0$. After substituting $Y=\widetilde h-aq$ the curvature polynomial in $q$ has leading coefficient $2a(a+1+1/n)$, which is bounded below by a positive constant. The lower-order coefficients are bounded on the support of $\chi$. Hence $-\chi^2\mathcal B+\mathcal A_\chi\le C\chi^2+C_1|\nabla\chi|^2$ in this region. Combining the two estimates gives \eqref{eq:cutoff}.
\end{proof}

\section{Proof of the diameter upper bound}\label{sec:contradiction}

We now estimate the same integral in two ways. The comparison
on the graph will give a uniform upper bound. The values of the
height on the two balls will force the integral to grow at least as
fast as $\varepsilon^{-2}$. We continue to write
$\Sigma=\Sigma_{u_\varepsilon}$ and $G=|\nabla u_\varepsilon|$.

We apply Proposition~\ref{prop:cutoff} to the transition region of
the graph. Decrease $\tau$ in that proposition if necessary so that $0<\tau<1/2$. Choose a smooth $\chi_0:\R\to[0,1]$ with $\chi_0=1$ on $[-\tau/2,\tau/2]$ and support in $[-\tau,\tau]$, and set
\[
 \chi=\chi_0(\varepsilon u_\varepsilon).
\]
The cutoff satisfies the support condition of the proposition.
To estimate its gradient, recall that $u_\varepsilon$ on the graph
is the restriction of the ambient height $\ell$. The intrinsic
gradient of $\ell$ is the tangential projection of the unit vector
$\partial_\ell$, so
\[
 |\nabla_\Sigma\chi|
 =\varepsilon|\chi_0'(\varepsilon\ell)|\,|\partial_\ell^\top|
 \le\varepsilon\|\chi_0'\|_\infty .
\]
This bound holds even where $G$ is large. Moreover, the area
element of the graph is $\dd A_\Sigma=P\dd V_g\dd y$, and hence
\begin{equation}\label{eq:graphmeasure}
 \dd\mu=N^{-1}\dd A_\Sigma=(1+G^2)\dd V_g\dd y.
\end{equation}
The circle has length one. It follows from \eqref{eq:C1} that
\[
 \int_{\{G<G_0\}}\chi^2\dd\mu\le (1+G_0^2)\Vol_g(M),\qquad
 \int_\Sigma|\nabla_\Sigma\chi|^2\dd\mu
 \le C\varepsilon^2\int_M(1+G^2)\dd V_g\le C'.
\]
The constants are independent of $\varepsilon$. Proposition~\ref{prop:cutoff} therefore gives
\begin{equation}\label{eq:uppermass}
 \int_\Sigma\chi^2\dd\mu\le C''.
\end{equation}

To see why this is impossible, consider the truncated, rescaled height on $M$,
\[
 v_\varepsilon=\max\big(-\tau/2,\min(\varepsilon u_\varepsilon,\tau/2)\big).
\]
By Lemma~\ref{lem:barriers}, for sufficiently small $\varepsilon$ this function is $-\tau/2$ on $B_-$ and $\tau/2$ on $B_+$. Since these balls have fixed positive volume, its squared $L^2$ distance from the constants is bounded below by a positive constant independent of $\varepsilon$. In fact, for every $d\in\R$,
\[
 \int_M(v_\varepsilon-d)^2\dd V_g\ge
 \Vol(B_-)(-\tau/2-d)^2+\Vol(B_+)(\tau/2-d)^2\ge c>0.
\]
The Poincar\'e inequality on the fixed compact connected manifold yields $\int_M|\nabla v_\varepsilon|^2\dd V_g\ge c'>0$. Almost everywhere that $\nabla v_\varepsilon$ is nonzero, we have $\chi=1$ and $\nabla v_\varepsilon=\varepsilon\nabla u_\varepsilon$. Using \eqref{eq:graphmeasure}, we deduce
\begin{equation}\label{eq:lowermass}
 c'\le\int_M|\nabla v_\varepsilon|^2\dd V_g
 \le\varepsilon^2\int_\Sigma\chi^2\dd\mu.
\end{equation}
This contradicts \eqref{eq:uppermass} as $\varepsilon\downarrow0$. Thus no pair of points can satisfy $d_g(p_-,p_+)>C_n$. This proves $\diam(M,g)\le C_n$ for $n\ge2$. Section~\ref{sec:nonattainment} excludes equality and thereby proves \eqref{eq:main}. When $n=1$, the condition is $K_g\ge2$ and the sine index-form test gives $\diam\le\pi/\sqrt2=C_1$.

\section{Nonattainment of the sharp bound}\label{sec:nonattainment}

\begin{proposition}[Nonattainment]\label{prop:nonattainment}
Under the hypotheses of Theorem~\ref{thm:main}, if $n\ge2$ then $\diam(M,g)<C_n$.
\end{proposition}

\begin{proof}
Suppose $d_g(p_-,p_+)=L=C_n$ and put $\lambda=n+1$.
In the preceding proof we chose $\kappa<\lambda$ to obtain the
positive lower bound $\lambda-\kappa$. This required room for a
comparison interval of length $2R_\kappa>L$ between the two balls.
At equality even the distance between the centers is too small for
such an interval.

We will allow $|\nabla s|$ to exceed one on a small annulus about
$p_-$. This permits a larger change in $s$ between the two points,
but introduces an error in the stability estimate. To cancel this
error we add the integral of a divergence on the graph. We first
derive the resulting comparison criterion, then construct $s$ and
the vector field in that divergence together.

\paragraph{A divergence on the graph}

For the moment take any smooth $s$ and smooth profiles $0<a\le1$
and $h$ satisfying the barrier conditions. Let $\Sigma$ be a graph
solving \eqref{eq:graphcurv}. We keep $N,w,\dd\mu$ from
Section~\ref{sec:lapse} and use the same cutoff $\chi$ as in
Section~\ref{sec:contradiction}, with the width of its support to
be chosen below.
Let $V$ be a smooth vector field on $M$, extended to the product,
and write $\diver_{\nu^\perp}V$ for the trace of
$\widehat\nabla V$ on the hyperplane perpendicular to a unit vector
$\nu$ in the product. Since the extension is constant in the flat
directions,
\[
 \diver_{\nu^\perp}V=\diver_g V-\inner{\widehat\nabla_\nu V}{\nu}.
\]
For the normal $\nu$ of the graph, differentiating
$V^\top=V-\langle V,\nu\rangle\nu$ tangentially gives
$\diver_\Sigma V^\top=\diver_{\nu^\perp}V-H\langle V,\nu\rangle$.
Integrating $\diver_\Sigma(\chi^2 e^{-w}V^\top)$ on the compact
graph therefore gives
\[
 0=\int_\Sigma\left[
 \chi^2\big(\diver_{\nu^\perp}V-H\inner{V}{\nu}
                 -\inner{V}{\nabla_\Sigma w}\big)
       +2\chi\inner{V}{\nabla_\Sigma\chi}\right]\dd\mu .
\]
Add this to $0\ge\int_\Sigma(\chi^2\mathcal B-\mathcal A_\chi)\dd\mu$,
which follows from \eqref{eq:weighted} and \eqref{eq:stability}.
Recall that the identity \eqref{eq:weighted} holds for arbitrary
smooth $s$. We will keep the exact projection of $\nabla a$ onto
$\D$ in the square completion. With $c=n/(n-1)$ as before, define
the following expression for $q\in\R$ and a unit vector $\nu$ in the
product at any point over $M$.
\begin{equation}\label{eq:divtest}
\begin{split}
 \mathcal R_V(q,\nu)={}&
 \lambda+h^2-(3a+1)hq+2a(a+c)q^2-(a'q-h')\nu(s)\\
 &+\diver_{\nu^\perp}V-\big(h+(1-a)q\big)\inner{V}{\nu}\\
 &-\frac{|\nabla_\D a+V_\D|^2}{16a}
       -\frac{|V_\D|^2}{16}-\frac{\inner{V}{T}^2}{8}.
\end{split}
\end{equation}
Here $T=J\nu$ and the subscript $\D$ denotes projection onto
$\{\nu,T\}^\perp$. We claim that strict positivity of
$\mathcal R_V(q,\nu)$ for all these arguments suffices to recover
the contradiction of Section~\ref{sec:contradiction}.

To see how the last line of \eqref{eq:divtest} arises, use
$\nabla_\Sigma w=(Z_++Z_-)/2+(Tw)T$. The terms in $Z_+$ that carry the factor $\chi^2$ are
\[
 a|Z_+|^2-\tfrac12\langle\nabla_\D a+V_\D,Z_+\rangle
 \ \ge\ -\frac{|\nabla_\D a+V_\D|^2}{16a}.
\]
Minimizing $|Z_-|^2-\tfrac12\langle V_\D,Z_-\rangle$ and
$2|Tw|^2-\langle V,T\rangle Tw$ gives the other two terms. The first two lines use $Y=h-aq$, $H=h+(1-a)q$
at $\varepsilon u=0$ and the leading bounds of Lemma~\ref{lem:extra}.

For fixed smooth data with $0<a\le1$, positivity gives a uniform
lower bound $b_0(1+q^2)$, $b_0>0$, since the leading coefficient is positive and
the data are translation invariant over the compact base. Reserving
a fraction $\delta$ of $a|Z_+|^2+|Z_-|^2+2|Tw|^2$ before completing
squares multiplies their three costs by $(1-\delta)^{-1}$.
Replacing $h$ by $h+\varepsilon u$ in the undifferentiated terms
changes the expression by at most $C\tau(1+|q|)$ on
$|\varepsilon u|\le\tau\le1$. Thus, as in
Proposition~\ref{prop:cutoff}, we retain half the lower bound for
small $\delta,\tau>0$. The reserved terms control
$|\nabla_\Sigma w|^2$. The errors in Lemma~\ref{lem:extra} are then
absorbed for large $G$, and the terms involving $\nabla_\Sigma\chi$
are bounded by a further small fraction of the positive terms plus
$C|\nabla_\Sigma\chi|^2$ by Young's inequality. For bounded $G$ the
added terms are at most linear in $q,\nabla_\Sigma w$, so the
bound $|B^+|^2\ge2q^2/n$ still suffices. This proves \eqref{eq:cutoff}
and hence the contradiction \eqref{eq:uppermass}--\eqref{eq:lowermass}.
In Lemma~\ref{lem:solvability} any finite bound for $|\nabla s|$ suffices.

\paragraph{A direction missed by the minimizing geodesics}

We need a vector field tangent to small spheres about $p_-$ whose
tangential divergence is positive where the minimizing geodesics
cross those spheres. Since the integral of a divergence over a
sphere vanishes, we first find room for its negative part.

Let $S_{p_-}M$ be the unit sphere in $T_{p_-}M$. The set $K$ of
initial directions of minimizing geodesics from $p_-$ to $p_+$
is closed, since it is the inverse image of $p_+$ under
$\xi\mapsto\exp_{p_-}(L\xi)$ on $S_{p_-}M$. Hence $K$ is compact.
It is also a proper subset. Indeed, if
$K=S_{p_-}M$, every unit-speed geodesic from $p_-$ would minimize
up to time $L$ and reach $p_+$. The open tangent ball of radius $L$ would then map
diffeomorphically onto $M\setminus\{p_+\}$ by the exponential map,
since each shorter segment minimizes beyond its endpoint.
The K\"ahler form $\omega$ would be exact on this punctured manifold and on
a ball about $p_+$. The two primitives differ by an exact one-form
on the punctured ball, which is simply connected since $2n\ge4$.
Writing the difference as $du$ and subtracting $d(\zeta u)$
from the first primitive, with $\zeta$ supported in the ball and
equal to one near $p_+$, gives a global primitive. This contradicts
$\int_M\omega^n>0$ by Stokes' theorem.

Put $r=d_g(p_-,\cdot)$ and fix a small closed normal annulus
$A=\{r_0\le r\le r_1\}$ with $0<r_0<r_1<L/2$.
Write $S_r$ for the geodesic sphere of radius $r$ about $p_-$.
There is a smooth field $X$ tangent to the spheres $S_r$ and supported
in the interior of $A$ such that $\diver_{S_r}X$ is nonnegative along
each radial segment with direction in $K$ and positive on a common
subinterval.
Indeed, in stereographic coordinates $y$ on the direction sphere
with pole outside $K$, write $\dd A_{S_r}=j(r,y)\dd y$ and take
\[
 X=\frac{\psi(r)\eta(y)}{j(r,y)}
       \sum_{i=1}^{2n-1}y_i\partial_{y_i},
 \qquad
 \diver_{S_r}X=\frac{(2n-1)\psi(r)}{j(r,y)}
 \quad\text{near } K .
\]
Here $\psi\ge0$ is a nonzero smooth bump in $(r_0,r_1)$ and $\eta$
is a smooth compactly supported cutoff equal to one near $K$.

\paragraph{Increasing the comparison length}

We first consider the limiting model $\kappa=\lambda$, for which
$2R_\lambda=L$. Write $a_*,h_*,q_*$ for the functions given by
\eqref{eq:model}--\eqref{eq:aode} on the first half of this
interval. The model formulas and the equation in $x$,
\eqref{eq:xode}, still apply at $\kappa=\lambda$. Only the strict
margin $\lambda-\kappa$ is lost. On $A$ we evaluate the functions
at $s=r$. They are smooth there and $a_*>0$. At $q=q_*$, the coefficient
of $\nu(s)$ in the first line of \eqref{eq:divtest} is $-S$ in
the notation of \eqref{eq:minpoly}. This suggests setting
\[
 S_*=a_*'q_*-h_*'>0,\qquad
 f=\frac{\diver_{S_r}X}{S_*(r)},\qquad g_t=(1+tf)^2g,
\]
with $f$ extended by zero. The purpose of dividing by $S_*$
is to balance the first-order change in $\nu(s)$ against the
divergence of $tX$ in \eqref{eq:divtest}. The auxiliary metric $g_t$
is used only to choose $s$. Every graph and all curvature estimates
still use $g$. For some $b>0$ and all
small $t>0$,
\[
 d_{g_t}(p_-,p_+)\ge L+bt .
\]
Indeed, $\int_\gamma f\dd s_g$ has a positive minimum over the
$g$-minimizers. Constant-speed $g_t$-minimizers subconverge in $C^1$
to $g$-minimizers as $t\downarrow0$ by the geodesic equation, and
their $g_t$-length is their $g$-length plus $t\int_\gamma f\dd s_g$.

Choose $\kappa_t=\lambda-\alpha t$ with $0<\alpha<2\lambda b/L$.
Then $2R_{\kappa_t}=L+\alpha Lt/(2\lambda)+O(t^2)$.
The function
\[
 s_t=(1-t^2)d_{g_t}(p_-,\cdot)-t^2
\]
takes values below $0$ and above $2R_{\kappa_t}$ at the two poles.
It is smooth on a neighbourhood of $A$ for small $t$, by smooth
dependence of normal coordinates. Outside $A$ it has local Lipschitz
constant at most $1-t^2$ in $g$. As in Section~\ref{sec:graphs},
truncate and smooth it there, leaving it unchanged near $A$, with
$|\nabla s_t|\le1$ off $A$ and with the required constant values on
two fixed balls for this $t$. The strict inequalities at the poles
allow us to fix the balls before choosing the endpoint values as
in Lemma~\ref{lem:barriers}.

\paragraph{Cancellation of the first variation}

Take $V=tX$ in \eqref{eq:divtest}, initially using the unsmoothed
profiles at $\kappa_t$, evaluated at $s_t$ on $A$. We first locate
the zeros at $t=0$, compute the variation there and then estimate
it uniformly nearby. At $t=0$,
$|\nabla_\D a|^2\le (a')^2(1-\nu(r)^2)$, so
$\mathcal R_0\ge\mathcal P(q,\nu(r))\ge0$. The only zeros are
$\nu=\partial_r$, $q=q_*(r)$. Indeed, in \eqref{eq:minpoly}
the bracket is strictly positive by $(a')^2\le4aS$ and $a+c>1$,
and \eqref{eq:atone} applies when $\nu(r)=1$.

At each such zero, keeping $q,\nu$ fixed, we have
$\nu(s_t)=1+tf+O(t^2)$, since $|\nabla s_t|=(1-t^2)(1+tf)$ on
$A$ and $\nabla s_0=\partial_r$. Smooth dependence gives $\nabla_\D a=O(t)$.
The last three terms of \eqref{eq:divtest} are $O(t^2)$. Moreover,
$\inner{X}{\nu}=0$ and $\diver_{\nu^\perp}X=\diver_{S_r}X$.
By \eqref{eq:atone} the first line with $\nu(s_t)$ replaced by $1$
is $\lambda-\kappa_t+O(t^2)$, since the model value of $q$ at
$(\kappa_t,s_t)$ differs from $q_*(r)$ by $O(t)$.
Consequently
\[
 \mathcal R_{tX}(q,\nu)
 =t\big(\alpha-S_*(r)f+\diver_{S_r}X\big)+O(t^2)
 =\alpha t+O(t^2).
\]

To make this estimate uniform in $q$ and $\nu$, put $U=\partial_r$.
For a point $x\in A$ and a unit vector $\nu$ over $x$, denote the
minimum of $\mathcal R_{tX}(q,\nu)$ over $q$ by $F_t(x,\nu)$
and its unique minimizer by $\bar q_t$. Writing $a,h$ for the
profiles at $(\kappa_t,s_t)$, we have
\[
 \mathcal R_{tX}(q,\nu)=2a(a+c)(q-\bar q_t)^2+F_t(x,\nu),\qquad
 \bar q_t=\frac{(3a+1)h+a'\nu(s_t)+(1-a)t\inner{X}{\nu}}
                    {4a(a+c)} .
\]
Since $a$ is bounded away from zero here, $F_t$ is smooth in $t,x,\nu$
on the compact bundle of unit vectors in $TM\oplus\R^2$ over $A$.
In \eqref{eq:minpoly}, the bracket is affine in $\theta$ and is at
least $S_*/2$ at $\theta=1$ and $S_*(1-1/(a_*+c))\ge S_*/n$ at
$\theta=-1$. Hence
\[
 F_0(x,\nu)\ge\frac{S_*(r)}{n}(1-\inner{\nu}{U})
 \ge d\,|\nu-U|^2,\qquad d=\frac{\min_A S_*}{2n}>0.
\]
At $\nu=U$ the minimizer at $t=0$ is $q_*(r)$, so stationarity in
$q$ and the preceding cancellation give $\dot F_0(x,U)=\alpha$.
Smoothness gives $|\dot F_0(x,\nu)-\alpha|\le C|\nu-U|$.
Taylor's formula therefore yields, uniformly,
\[
 F_t(x,\nu)\ge d|\nu-U|^2+\alpha t-Ct|\nu-U|-Ct^2
 \ge \tfrac d2|\nu-U|^2+\tfrac\alpha2 t
\]
for all sufficiently small $t>0$. The minimizers $\bar q_t$ are
uniformly bounded, so $\mathcal R_{tX}(q,\nu)\ge c_A t(1+q^2)$
on $A$ for some $c_A>0$.

Fix such a $t$. On $A$, a $C^1$ perturbation of $a,h$ of size
$\eta$ changes \eqref{eq:divtest} by at most $C\eta(1+q^2)$,
since $a$ is bounded away from zero there. We may therefore choose
the smooth approximation in Proposition~\ref{prop:coeff} so that
$\mathcal R_{tX}\ge \tfrac12 c_A t(1+q^2)$ on $A$.
Off $A$, $V=0$ and $|\nabla s_t|\le1$, so
$\mathcal R_0\ge\mathcal P(q,\nu(s_t))>0$ by \eqref{eq:smoothedpoly}.
We have thus obtained the required strict positivity everywhere.
For this fixed $t$, letting $\varepsilon\downarrow0$ again gives the
incompatible estimates \eqref{eq:uppermass} and \eqref{eq:lowermass}.
This excludes equality.
\end{proof}

\section{Sharpness on projective space}\label{sec:sharp}

To show that $C_n$ is optimal, we construct metrics on $\CP^n$
for which the distance between the two coordinate points
\[
 p_+=[1:0:\cdots:0],\qquad p_-=[0:1:0:\cdots:0]
\]
tends to $C_n$. The metrics collapse to an interval. We first
describe this interval, including the measure that arises from
normalized volume.
Consider the Fubini--Study ball of radius $R_n=C_n/2$ from
Section~\ref{sec:geometry}. Let $s$ denote the distance from its centre
and put $k=1/\sqrt2$. In geodesic polar coordinates about the centre
of the ball, let $\theta$ denote the initial unit direction and
$d\theta$ the round measure on the sphere of directions. The product
of the angular length factors from Section~\ref{sec:separator}, one
in the $J\nu$ direction and $2n-2$ in the remaining directions,
gives the volume element up to a constant factor,
\[
 A(s)\dd s\dd\theta,\qquad
 A(s)=\sin^{2n-1}(ks)\cos(ks).
\]
Consequently, the Laplacian of a radial function $f=f(s)$ is given by
\[
 \Delta f=\frac{1}{A(s)}\frac{d}{ds}\big(A(s)f'(s)\big).
\]
Consider the function
\[
 \Phi(s)=\frac{(n+1)\cos^2(ks)-1}{n}.
\]
A direct calculation gives
\[
 A\Phi'=-\frac{2k(n+1)}{n}\sin^{2n}(ks)\cos^2(ks),
\]
and hence, using $k^2=1/2$,
\[
 (A\Phi')'=-2(n+1)A\Phi.
\]
Thus $-\Delta\Phi=2(n+1)\Phi$. Moreover, $\Phi$ is smooth at the
centre and positive up to its first zero
\[
 R_n=\sqrt2\arctan\sqrt n=C_n/2.
\]
It follows that $\Phi$ is a positive Dirichlet eigenfunction on the
Fubini--Study ball of radius $R_n$. By orthogonality of eigenfunctions
corresponding to distinct eigenvalues and positivity of the first
Dirichlet eigenfunction, we conclude that
\[
 \mu_1(B^{\CP^n}_{R_n})=2(n+1).
\]

Take two copies of $[0,R_n]$ and identify their endpoints at $s=R_n$.
Give each copy the measure proportional to $A(s)\dd s$ of total mass
$1/2$. Use $r=\Phi(s)$ on one half and $r=-\Phi(s)$ on the other.
Since $1-|r|=\frac{n+1}{n}\sin^2(ks)$, the resulting interval
$[-1,1]$ has probability measure and line element
\begin{equation}\label{eq:introinterval}
 \varrho(r)\dd r=\frac n2(1-|r|)^{n-1}\dd r,\qquad
 ds^2=\frac{dr^2}{F(r)},\qquad
 F(r)=\frac{2}{n}(1-|r|)(1+n|r|).
\end{equation}
Here $F(r)=|\Phi'(s)|^2$, and the distance between the two endpoints
is $2R_n=C_n$.

The coordinate $r$ has two features that guide the construction.
Its distribution is $\varrho(r)\dd r$, and its squared gradient in
the interval metric is $F(r)$. On projective space we will use the
Hamiltonian of opposite rotations of the first two coordinates as
an analogue of $r$. It has exactly the desired distribution for
each metric in the family. Its energy density approaches the model
in a weaker sense, which will require a separate argument to obtain
a distance bound.

For a K\"ahler form $\omega$ let $\rho(\omega)$ denote its Ricci
form, given by $\rho(\omega)(X,Y)=\Ric_g(JX,Y)$ for the associated
metric $g$. We write $g_\alpha$ for the metric associated with
$\omega_\alpha$ and $[\omega_\alpha]$ for its cohomology class.

\begin{proposition}\label{prop:sharp}
For each $n\ge2$, there are smooth K\"ahler forms $\omega_\alpha$ on $\CP^n$, $\alpha\downarrow0$, with $[\omega_\alpha]=\alpha[\omega_{\FS}]=2\pi\alpha c_1(\CP^n)/(n+1)$, $\rho(\omega_\alpha)>(n+1)\omega_\alpha$, and
\[
 \lim_{\alpha\downarrow0} d_{g_\alpha}([1:0:\cdots:0],[0:1:0:\cdots:0])=C_n.
\]
In particular $\Vol(g_\alpha)\to0$ and $\diam(g_\alpha)\to C_n$. With their normalized Riemannian volume measures, the manifolds converge in the measured Gromov--Hausdorff sense to \eqref{eq:introinterval}.
\end{proposition}

\subsection{A family of twisted metrics}
Put $N_0=n+1$. On the dense complex torus, where no homogeneous
coordinate vanishes, write a point as
$[e^{\xi_0+i\vartheta_0}:\cdots:e^{\xi_n+i\vartheta_n}]$.
Multiplying all coordinates by a common scalar allows us to
normalize the logarithmic moduli by
\[
 \xi\in V=\{\xi\in\R^{N_0}:\textstyle\sum_{i=0}^n\xi_i=0\}.
\]
The angles $\vartheta_i$ are taken modulo a common rotation and
their periods. In local angular coordinates we use the same
zero-sum normalization for their differentials. For a
torus-invariant potential $U=U(\xi)$ with
$\omega=2i\partial\bar\partial U$, the real metric has two equal
blocks $D^2U$ in the logarithmic and angular variables and no
mixed block. Here $D^2$ denotes the ordinary Hessian on $V$.
The potential
\[
 U_0=\frac12\log\sum_{i=0}^n e^{2\xi_i}
\]
represents the Fubini--Study class $[\omega_{\FS}]=2\pi c_1(\CP^n)/N_0$ and has Ricci form $N_0\omega_{\FS}$.

To produce a long direction separating the first two coordinate vertices, we use a twist whose dominant monomials have equal exponents in those two coordinates. They are insensitive to opposite dilations of the first two coordinates, while the other monomials retain strict positivity of the twist. For $0<\alpha<1/2$ define
\begin{equation}\label{eq:twist}
 B_\alpha=\frac14\log\left(e^{2(\xi_0+\xi_1)}
 +\sum_{i=2}^n e^{4\xi_i}+e^{-\alpha^{-3}}\left(\sum_{i=0}^n e^{2\xi_i}\right)^2\right).
\end{equation}
All monomials of degree two in the homogeneous variables occur with strictly positive weights in the sum of squared norms inside the logarithm. The weighted Veronese embedding therefore gives a smooth positive form $\beta_\alpha=2i\partial\bar\partial B_\alpha$ in $[\omega_{\FS}]$. The potentials $B_\alpha$ and $U_0$ differ by a smooth global function. By the continuity-path theorem of Sz\'ekelyhidi \cite[Theorem~1 and Lemma~5]{Sze}, there is a smooth solution of
\[
 \rho(\widetilde\omega_\alpha)=N_0\big(\alpha\widetilde\omega_\alpha+(1-\alpha)\beta_\alpha\big),
 \qquad [\widetilde\omega_\alpha]=[\omega_{\FS}].
\]
Indeed, to apply the theorem as stated in the anticanonical class, use the reference form $N_0\beta_\alpha$ and the metric $N_0\omega_{\FS}$, whose Ricci form is strictly larger than $\alpha N_0\omega_{\FS}$. Divide the solution in that class by $N_0$ to obtain the displayed equation. This rescaling puts the continuity path in the Fubini--Study normalization. Choose the solution along this path. The time-zero solution is unique as a metric, and local uniqueness along the path follows from the openness argument for a strictly positive twist (as in \cite[Lemmas~4--5]{Sze}). Thus the solution is invariant under the compact torus and under the interchange of the first two homogeneous coordinates, which preserve the reference form. Define $\omega_\alpha=\alpha\widetilde\omega_\alpha$. Then
\begin{equation}\label{eq:twistedKE}
 \rho(\omega_\alpha)=N_0\omega_\alpha+N_0(1-\alpha)\beta_\alpha>N_0\omega_\alpha.
\end{equation}

Let $e_0,\ldots,e_n$ be the coordinate vectors of $\R^{N_0}$.
The vector $b_0=e_0-e_1$ generates opposite dilations of the
first two coordinates in logarithmic variables. We separate this
direction from the others by writing
\[
 \xi=\frac{t}{\alpha}b_0+z,\qquad
 z\in\mathcal Z=V\cap b_0^\perp,\qquad
 t=\frac{\alpha}{2}(\xi_0-\xi_1).
\]
We call $t$ the longitudinal coordinate and use orthonormal
coordinates on $\mathcal Z$ for the transverse variable $z$.
The factor $1/\alpha$ compensates for the shrinking K\"ahler
class, as the gradient range below will show.

Let $U_\alpha(t,z)$ be the torus-invariant potential of
$\omega_\alpha$ chosen so that $U_\alpha-\alpha U_0$ extends
smoothly to $\CP^n$ and $U_\alpha(0,0)=0$. Interchanging the
first two coordinates changes $t$ to $-t$ and fixes $z$, so
$U_\alpha$ is even in $t$. Write $W_\alpha=(1-\alpha)B_\alpha$
in these coordinates. The real Monge--Amp\`ere equation equivalent
to \eqref{eq:twistedKE} is
\begin{equation}\label{eq:MA}
 \det D^2U_\alpha=C_\alpha e^{-2N_0(U_\alpha+W_\alpha)}
\end{equation}
for a positive constant $C_\alpha$, where the Hessian is now taken
in $(t,z)$. Indeed, the Ricci form is
$-i\partial\bar\partial\log\det D^2U_\alpha$ on the torus.
Thus $\log\det D^2U_\alpha+2N_0(U_\alpha+W_\alpha)$ has zero
Hessian and is affine. To see why its linear part vanishes, first
observe that $\log\det D^2U_0+2N_0U_0$ is constant in the original
$\xi$ coordinates. The determinant of the Fubini--Study Hessian is
proportional to $(\sum e^{2\xi_i})^{-N_0}$, since $\sum\xi_i=0$. For each fixed $\alpha$, both $U_\alpha+W_\alpha-U_0$ and the logarithmic ratio of the volume densities of $\omega_\alpha$ and the reference metric are bounded on the torus by smooth extension on projective space. The affine function obtained by integrating the Ricci equation is therefore bounded and hence constant. The linear change of log coordinates changes this constant but does not introduce a linear term.

To describe the gradient image in the original $\xi$ coordinates,
let $\Delta_0$ be the centered standard simplex in $V$, whose
vertices are $e_i-(1,\ldots,1)/N_0$. Its support function on $V$
is $\max_i\xi_i$. The formula for $U_0$ shows that $U_\alpha$
differs by a bounded function from $\alpha\max_i\xi_i$. It follows
that the image of the gradient in $\xi$ is the interior of
$\alpha\Delta_0$. For any slope in the interior, subtracting the corresponding affine function gives a coercive strictly convex function with a unique minimum. The support-function bound excludes slopes outside $\alpha\Delta_0$, and the gradient image is open by strict positivity of the Hessian. In the new coordinates this proves
\begin{equation}\label{eq:moments}
 p_\alpha=(U_\alpha)_t\in(-1,1),\qquad |\nabla_z U_\alpha|\le C\alpha.
\end{equation}
To interpret $p_\alpha$, let $X_\alpha$ generate the rotations of
angular velocity $b_0/\alpha$. The two metric blocks above give
$\iota_{X_\alpha}\omega_\alpha=-dp_\alpha$, which is our convention
for the Hamiltonian of a vector field. We have normalized it to
range from $-1$ to $1$ on $\CP^n$.

Let $\mu_\alpha$ denote the pushforward to $(t,z)$ of Riemannian
volume divided by the total volume of $g_\alpha$. The volume density
is proportional to $\det D^2U_\alpha$, and the angular variable
is uniformly distributed on its torus independently of $(t,z)$. Thus, with $Z_\alpha$ the integral of the exponential over
$\R\times\mathcal Z$,
\begin{equation}\label{eq:prob}
 \dd\mu_\alpha=Z_\alpha^{-1}e^{-2N_0(U_\alpha+W_\alpha)}\dd t\dd z.
\end{equation}
The gradient map $DU_\alpha$ has Jacobian $\det D^2U_\alpha$,
so \eqref{eq:MA} shows that it carries $\mu_\alpha$ to uniform
probability on its image. Writing a point of the original gradient
simplex as $\alpha(y-(1,\ldots,1)/N_0)$, the chain rule gives
$p_\alpha=y_0-y_1$. Thus $p_\alpha$ has the distribution of
$r=y_0-y_1$ for uniform $y$ in the barycentric simplex
$\{y_i\ge0,\ \sum y_i=1\}$. For $0\le r<1$ the slice at $r$
is obtained from the central slice by $y\mapsto r e_0+(1-r)y$.
Its $(n-1)$-dimensional volume is therefore $(1-r)^{n-1}$ times
the central volume. Interchanging the first two coordinates treats
$r<0$. Normalizing the resulting density gives
\begin{equation}\label{eq:tent}
 \varrho(r)=\frac n2(1-|r|)^{n-1},\qquad -1<r<1.
\end{equation}
The Hamiltonian extends smoothly to the whole of projective
space. Indeed, differentiating $\alpha U_0$ in $t$ gives
$(|Z_0|^2-|Z_1|^2)/\sum_i|Z_i|^2$ in homogeneous coordinates
$[Z_0:\cdots:Z_n]$. Differentiating the smooth global function
$U_\alpha-\alpha U_0$ in $t$ amounts to applying the vector field
of opposite real dilations with speeds $\pm1/\alpha$. This field
vanishes at both coordinate points, so
$p_\alpha(p_+)=1$ and $p_\alpha(p_-)=-1$.

\subsection{The limiting longitudinal profile}\label{sec:profile}
We next show how the fixed distribution of $p_\alpha$ determines
its limiting dependence on $t$. The bound on $\nabla_z U_\alpha$
in \eqref{eq:moments} forces any locally uniform limit of the
potentials to depend only on $t$. To pass the distribution to the
limit we must also show that the measures $\mu_\alpha$ are tight,
that is, that compact sets independent of $\alpha$ capture
arbitrarily close to the full mass for small $\alpha$.

On compact subsets of $(t,z)$ space, the functions $W_\alpha$ converge smoothly to
\[
 W(z)=\frac14\log\left(e^{2(z_0+z_1)}+\sum_{i=2}^n e^{4z_i}\right).
\]
Also $W_\alpha\ge(1-\alpha)W$ by \eqref{eq:twist}, and $W(z)\ge c|z|-C$ because $z_0=z_1$ and $\sum z_i=0$. The values $W_\alpha(0)$ are bounded uniformly. The functions $U_\alpha+W_\alpha$ have bounded gradients for each fixed $\alpha$ and differ by a bounded function from a coercive support function in the original log coordinates. Integrating the divergence of $(t,z)e^{-2N_0(U_\alpha+W_\alpha)}$ gives
\[
 \int\inner{(t,z)}{\nabla(U_\alpha+W_\alpha)}\dd\mu_\alpha=\frac{n}{2N_0}.
\]
By convexity, $\inner{(t,z)}{\nabla W_\alpha}\ge W_\alpha-W_\alpha(0)$, while $\inner{z}{\nabla_z U_\alpha}\ge-C\alpha|z|$ and $tp_\alpha\ge0$ by \eqref{eq:moments} and evenness. Consequently
\begin{equation}\label{eq:tight}
 \int(tp_\alpha+c'|z|)\dd\mu_\alpha\le C'
\end{equation}
for all sufficiently small $\alpha$. The fixed atomless law \eqref{eq:tent} yields
\[
 \mu_\alpha(|t|>T)\le\int_{-\delta}^{\delta}\varrho(r)\dd r+\frac{C'}{T\delta}
 \quad(0<\delta<1).
\]
This proves tightness of $\mu_\alpha$. The normalizing constants $Z_\alpha$ in \eqref{eq:prob} are bounded above and below, using the local uniform bounds from \eqref{eq:moments}, the local bounds for $W_\alpha$, and tightness (a fixed compact set contains mass at least $1/2$ for small $\alpha$).

From any sequence $\alpha\downarrow0$ we may therefore extract a subsequence along which $Z_\alpha\to Z>0$ and $U_\alpha$ converges locally uniformly to an even convex Lipschitz function $u(t)$ of the single variable $t$, with $u(0)=0$. The limiting probability on log coordinates is
\[
 \dd\mu=Z^{-1}e^{-2N_0(u(t)+W(z))}\dd t\dd z.
\]
Where $u$ is differentiable, convexity and the bounds by difference quotients give $p_\alpha(t,z)\to u'(t)$ uniformly for $z$ in compact sets. Thus by tightness, local convergence of densities, and \eqref{eq:tent}, the nondecreasing derivative $u'$ transports the positive density proportional to $e^{-2N_0u(t)}\dd t$ onto $\varrho(r)\dd r$. A jump of $u'$ would omit an interval of target values of
positive measure. A constant interval would give an atom in the
target distribution. Both are impossible. Its endpoint limits must be $-1$ and $1$ by the same full-support argument. Hence $r(t)=u'(t)$ is continuous, strictly increasing onto $(-1,1)$, and the difference quotient bounds now give local uniform convergence of $p_\alpha$ to $r$.

Let $c_0$ normalize $e^{-2N_0u(t)}\dd t$ to a probability measure.
Since $r$ is increasing, the equality of distributions reads
\[
 \int_{-1}^{r(t)}\varrho(\sigma)\dd\sigma
       =c_0\int_{-\infty}^t e^{-2N_0u(b)}\dd b .
\]
The density $\varrho$ is continuous and positive in $(-1,1)$.
Inverting its cumulative distribution gives $r\in C^1$ with
$\varrho(r)r'=c_0e^{-2N_0u(t)}>0$. Regard this product as a
function of $r$ using the inverse $t=t(r)$. Differentiating its
right side and using $u'=r$ gives
$d(\varrho(r)r')/dr=-2N_0r\varrho(r)$. The product tends to zero
as $r\uparrow1$ because $u(t)\to\infty$ as $t\to\infty$.
Integration gives
\begin{equation}\label{eq:speed}
 r'=F(r),\qquad F(r)=\frac{2N_0\int_r^1 \sigma\varrho(\sigma)\dd\sigma}{\varrho(r)}
       =\frac{2(1-|r|)(1+n|r|)}{n}.
\end{equation}
The last equality follows by elementary integration on $r\ge0$ and reflection on the other half.

We shall also use uniform tail estimates. Evenness, nonconstancy of $u$, and local convergence imply $U_\alpha(t,0)\ge c|t|-C$ along the subsequence, by comparing secant slopes from a fixed positive $t$. By \eqref{eq:moments}, $U_\alpha(t,z)\ge c|t|-C-C\alpha|z|$. Hence the density of $\mu_\alpha$ is bounded by $C e^{-c'(|t|+|z|)}$ for small $\alpha$. From the monomial formula \eqref{eq:twist}, $|(W_\alpha)_t|\le C/\alpha$ globally, while on $|t|+|z|\le\alpha^{-1}$ the relative contribution of the $t$-dependent summands is $O(e^{-\alpha^{-3}+C/\alpha^2})$. These facts imply
\begin{equation}\label{eq:Wsmall}
 \|(W_\alpha)_t\|_{L^j(\mu_\alpha)}\longrightarrow0\qquad(1\le j<\infty).
\end{equation}
Indeed the derivative tends uniformly to zero on this expanding region, and the uniform exponential tail absorbs any fixed power of $\alpha^{-1}$ on its complement.

\subsection{A distance calibration stable under collapse}
To obtain a distance lower bound that holds for all paths, we
seek a function $f$ with controlled Lipschitz constant and large
difference in values at the marked points. Indeed, any such
function satisfies
\[
 |f(p_+)-f(p_-)|\le\Lip_{g_\alpha}(f)\,d_{g_\alpha}(p_+,p_-).
\]
We call a function used in this way a \emph{distance calibration}.
The interval metric suggests integrating $1/\sqrt{F}$ and
composing the result with $p_\alpha$. The issue is to control the
gradient of this composition on the whole of $\CP^n$.

We begin with two identities for $p_\alpha$. Since
$p_\alpha=\partial_t U_\alpha$, the covector $dp_\alpha$ is the
$t$-column of the logarithmic metric block $D^2U_\alpha$. Thus
$\nabla p_\alpha=\partial_t$ on the dense torus. Taking its
divergence amounts to differentiating the logarithm of the volume
density, which is proportional to $\det D^2U_\alpha$. By
\eqref{eq:MA} we obtain
\begin{equation}\label{eq:ham}
 \Delta p_\alpha=-2N_0(p_\alpha+(W_\alpha)_t),\qquad
 |\nabla p_\alpha|^2=(U_\alpha)_{tt}.
\end{equation}
These identities use the real Laplacian and metric. The first holds on all of projective space by smooth extension of the Hamiltonians, and the second describes the energy density on the full-measure dense torus. In particular the $p_\alpha$ are uniformly bounded, and their Laplacians are uniformly bounded in $L^j$ for any finite $j$ with respect to normalized volume.

\subsection{Uniform heat estimates}\label{sec:heat}
Heat flow serves two purposes. First we use the Laplacian
estimate above to give $p_\alpha$ a Lipschitz bound independent of
$\alpha$. We then use heat flow a second time in
Section~\ref{sec:calibration} to obtain the sharp bound for the
calibrations. Since the total volume tends to zero, we state the
estimates for normalized volume and include the proofs to track the
constants.

Let $(M,g)$ be a compact connected Riemannian $d$-manifold with
$\Ric\ge0$ and $\diam(M,g)\le D$. Write $\nu=dV_g/\Vol_g(M)$.
For $s>0$ let $P_s f$ be the solution at time $s$ of the heat
equation $\partial_s h=\Delta h$ with initial value $f$. Its kernel
$K_s$ relative to $\nu$ is defined by
$P_s f(x)=\int_M K_s(x,y)f(y)\dd\nu(y)$. For $0<s\le1$ we have
\begin{equation}\label{eq:heat}
 \|K_s\|_\infty\le C s^{-d/2},\qquad
 \|\nabla P_s f\|_\infty\le C_j s^{-1/2-d/(2j)}\|f\|_{L^j(\nu)},
 \quad 1\le j\le\infty.
\end{equation}
The constants depend only on $d,D,j$. For the first estimate, for a positive heat solution write $v=\log h$ and $A=s(|\nabla v|^2-v_s)=-s\Delta v$. The Bochner formula yields
\[
 (\Delta-\partial_s)A\ge-A/s+2A^2/(ds)-2\inner{\nabla v}{\nabla A}.
\]
The maximum principle gives $A\le d/2$ (for kernel initial data start at positive time and send the initial time to zero). Integrating $v_s+\inner{\nabla v}{\dot\gamma}\ge-d/(2s)-|\dot\gamma|^2/4$ along a minimizing constant-speed curve between times $s$ and $2s$, and integrating over a ball of radius $\sqrt s$ in the final variable, yields
\[
 K_s(x,y)\le 2^{d/2}e^{1/4}/\nu(B(y,\sqrt s)).
\]
The normalized Bishop volume inequality $\nu(B(y,r))\ge\min(1,(r/D)^d)$ follows from the monotonicity of the polar Jacobian divided by $r^{d-1}$ up to the cut radius, with the Jacobian extended by zero thereafter. This proves the kernel estimate. Bochner's formula and the maximum principle give
$|\nabla P_s f|^2\le P_s|\nabla f|^2$. Hence, for $0<b<s$,
\[
 \frac{d}{db}P_b\big((P_{s-b}f)^2\big)
    =2P_b|\nabla P_{s-b}f|^2\ge2|\nabla P_s f|^2 .
\]
Integration gives $2s|\nabla P_s f|^2\le P_s(f^2)-(P_s f)^2$. Apply this last estimate to $P_{s/2}f$ at time $s/2$, together with the kernel bound and H\"older's inequality, to obtain the gradient estimate in \eqref{eq:heat}.

In our family we have a uniform diameter bound already by the usual Bonnet--Myers estimate, and we use $d=2n$. Equation \eqref{eq:ham}, \eqref{eq:Wsmall}, and the heat representation
\[
 p_\alpha=P_1p_\alpha-\int_0^1 P_s\Delta p_\alpha\dd s
\]
give a uniform Lipschitz bound for $p_\alpha$. Indeed, choosing
a finite $j>d$ in \eqref{eq:heat} makes $1/2+d/(2j)<1$, so the
gradient estimate for the integrand is integrable at zero.

\subsection{Completion of the distance lower bound}\label{sec:calibration}
On the model interval the primitive of $F^{-1/2}$ is a distance coordinate. We approximate this primitive by smooth functions with bounded derivative, transfer them to projective space by composition with $p_\alpha$, and finally regularize by the heat flow. Let $\varphi$ be smooth on $[-1,1]$ with $\varphi'$ compactly supported in $(-1,1)$ and $\varphi'(r)^2F(r)\le1$. Put $f_\alpha=\varphi(p_\alpha)$. These functions have uniformly bounded Lipschitz constants. We continue along the subsequence of
Section~\ref{sec:profile}. Torus invariance of $f_\alpha$ and the metric implies that
$|\nabla f_\alpha|^2$ depends only on $(t,z)$.
In these coordinates the measures
$|\nabla f_\alpha|^2\dd\mu_\alpha$ converge weakly on compact sets to
\begin{equation}\label{eq:energylimit}
 \varphi'(r(t))^2F(r(t))\dd\mu\le\dd\mu.
\end{equation}
Indeed, $|\nabla f_\alpha|^2=\varphi'(p_\alpha)^2(U_\alpha)_{tt}$ by \eqref{eq:ham}, the nonnegative measures $(U_\alpha)_{tt}\dd t\dd z$ converge distributionally to $u''(t)\dd t\dd z$, and the continuous multiplier $\varphi'(p_\alpha)^2\dd\mu_\alpha/(\dd t\dd z)$ converges uniformly on compact sets. Nonnegativity bounds the local masses, justifying multiplication by these varying continuous factors. We also have uniform tightness of the energy measures from the uniform Lipschitz estimate.

Weak convergence in \eqref{eq:energylimit} allows the pointwise
gradients to exceed one on small sets. To bound the gradient
everywhere, fix a positive heat time and use
$|\nabla P_s f_\alpha|^2\le P_s|\nabla f_\alpha|^2$. We claim
that for each fixed $s\in(0,1]$,
\begin{equation}\label{eq:heatcalib}
 \limsup_{\alpha\downarrow0}\Lip_{g_\alpha}(P_s f_\alpha)\le1
\end{equation}
along the subsequence. To see this, for an arbitrary sequence of points $x_\alpha$ average the heat kernel $K_s(x_\alpha,\cdot)$ over the angles and denote the result by $k_\alpha(t,z)$. The heat kernel bounds and their gradient version in \eqref{eq:heat}, applied using symmetry of the kernel and splitting the heat time, give a uniform supremum and Lipschitz bound (in $g_\alpha$) for $K_s(x_\alpha,\cdot)$ at fixed $s$. The bounded gradient of the convex potential gives a particularly simple estimate for distances in log coordinates. Write $\zeta=(t,z)$ and let $v$ be any displacement in this coordinate space. The length of the straight segment $\zeta+\lambda v$, $0\le\lambda\le1$, at fixed angles is bounded by
\[
 \left(\int_0^1 v^{\mathsf T}D^2U_\alpha(\zeta+\lambda v)v\dd\lambda\right)^{1/2}
 =\big\langle v,DU_\alpha(\zeta+v)-DU_\alpha(\zeta)\big\rangle^{1/2}
 \le C|v|^{1/2},
\]
by \eqref{eq:moments}. Thus the $k_\alpha$ are uniformly bounded and equicontinuous in log coordinates. After extracting a subsequence realizing the desired upper limit, they converge locally uniformly to a nonnegative function $k(t,z)$. No pointwise convergence of the metrics or of the angular directions is needed. The angle averages suffice because the energies and the volume density are torus-invariant. By \eqref{eq:energylimit}, tightness, and uniform boundedness of the kernels,
\begin{align*}
 \limsup_{\alpha\downarrow0} P_s|\nabla f_\alpha|^2(x_\alpha)
 &\le\int k\dd\mu\;=\lim_{\alpha\downarrow0}P_s1(x_\alpha)=1.
\end{align*}
Since the points $x_\alpha$ were arbitrary, the estimate also holds for sequences realizing the supremum. Bochner contraction $|\nabla P_s f_\alpha|^2\le P_s|\nabla f_\alpha|^2$ then proves \eqref{eq:heatcalib}.

We must still check that smoothing changes the values at the
marked points by a uniformly small amount as $s\downarrow0$.
Write $d_x(y)=d_g(x,y)$. For a Lipschitz function $f$ on a compact
connected $d$-manifold with $\Ric\ge0$, the estimate
\begin{equation}\label{eq:heatapprox}
 \|P_s f-f\|_\infty\le\Lip(f)\sqrt{2ds}
\end{equation}
follows from $\Delta d_x^2\le2d$ distributionally, and Cauchy--Schwarz. To verify the distance-square inequality, integrate $2r\partial_r$ by parts in polar coordinates using $\partial_r\log J_{\rm polar}\le(d-1)/r$ up to the cut radius. Here $J_{\rm polar}$ is the volume density in geodesic polar
coordinates centered at $x$. The contribution to $\Delta d_x^2$
from the upper endpoint is nonpositive and the term at the origin
vanishes. Testing against the positive heat kernel and integrating in time gives $P_s d_x^2(x)\le2ds$, and hence \eqref{eq:heatapprox}.

Let $L_\varphi$ be a common Lipschitz bound for the functions
$f_\alpha$. Since $p_\alpha(p_\pm)=\pm1$, \eqref{eq:heatapprox}
and the definition of the Lipschitz constant give
\[
 \varphi(1)-\varphi(-1)\le
 2L_\varphi\sqrt{2ds}
 +\Lip_{g_\alpha}(P_s f_\alpha)\,d_{g_\alpha}(p_+,p_-).
\]
First let $\alpha\downarrow0$ along a sequence realizing the
lower limit of these distances in our subsequence. By
\eqref{eq:heatcalib} the upper limit of the Lipschitz constants
at this fixed $s$ is at most one. Letting $s\downarrow0$ now gives
\[
 \liminf_{\alpha\downarrow0}d_{g_\alpha}(p_+,p_-)\ge\varphi(1)-\varphi(-1).
\]
Taking smooth nonnegative derivatives $\varphi'$ supported in exhausting compact subintervals and approximating $1/\sqrt F$ from below shows that the supremum of the right side is
\begin{align*}
 \int_{-1}^1\frac{\dd r}{\sqrt{F(r)}}
 &=2\sqrt{\frac n2}\int_0^1\frac{\dd r}{\sqrt{(1-r)(1+nr)}}\\
 &=2\sqrt2\arcsin\sqrt{\frac n{n+1}}=C_n.
\end{align*}
The substitution $y=\sqrt{n(1-r)/(n+1)}$ evaluates the integral.
Since the calibrations are defined on all of $\CP^n$, the distance
bound includes paths through the projective divisors.

The preceding compactness and estimates hold along a subsequence of every sequence $\alpha\downarrow0$. Thus the lower limit for the marked distance is at least $C_n$ along the full family. The upper bound already proved and \eqref{eq:twistedKE} give $d_{g_\alpha}(p_+,p_-)\le\diam(g_\alpha)\le C_n$. Finally, the class identity gives $\Vol(g_\alpha)=\alpha^n\Vol(g_{\FS})\to0$. This proves the sharp diameter assertion in Proposition~\ref{prop:sharp}, and hence Theorem~\ref{thm:main}.

\subsection{The collapsed metric-measure limit}
We have proved convergence of the distance between the two
marked points. To identify the limit of the entire manifold, we
will show that the Hamiltonian, expressed in the distance
coordinate of \eqref{eq:introinterval}, approximates all pairwise
distances uniformly. Write $\ell$ for that coordinate, measured
from $r=-1$, and $\gamma_\alpha$ for the curve on the dense torus
obtained by varying $t$ with all other coordinates zero. Thus
\[
 \ell(r)=\int_{-1}^r\frac{\dd\sigma}{\sqrt{F(\sigma)}}\in[0,C_n],\qquad
 \gamma_\alpha(t)=(t,0,0),
\]
where the entries of $\gamma_\alpha$ are the longitudinal,
transverse and angular coordinates. Along the subsequence already
chosen, the segment estimate in Section~\ref{sec:calibration} gives
the following bounds for lengths at fixed angles along the $t$ and
$z_j$ directions, respectively,
\[
 L_{\mathrm{seg}}\le\sqrt{2|\Delta t|},\qquad
 L_{\mathrm{seg}}\le C\sqrt{\alpha|\Delta z_j|}.
\]
The second bound follows from $|\nabla_z U_\alpha|\le C\alpha$. Moreover, for any fixed $t_1<t_2$ the length along $\gamma_\alpha$ is bounded, for each partition $t_1=t^{(0)}<\cdots<t^{(k)}=t_2$, by
\[
 \sum_{i=0}^{k-1}\sqrt{(t^{(i+1)}-t^{(i)})
    \big(p_\alpha(t^{(i+1)},0)-p_\alpha(t^{(i)},0)\big)}.
\]
Taking the upper limit and refining the partition gives the upper distance bound $\int_{t_1}^{t_2}\sqrt{r'(t)}\dd t=\ell(r(t_2))-\ell(r(t_1))$. For the reverse inequality apply the calibrations of
Section~\ref{sec:calibration} to $\gamma_\alpha(t_1)$ and
$\gamma_\alpha(t_2)$. Their Hamiltonian values converge to
$r(t_1)$ and $r(t_2)$, respectively, so approximating $F^{-1/2}$
on that subinterval gives the required lower bound. Consequently
\begin{equation}\label{eq:centraldist}
 d_{g_\alpha}(\gamma_\alpha(t_1),\gamma_\alpha(t_2))\longrightarrow
 |\ell(r(t_2))-\ell(r(t_1))|.
\end{equation}
The segment bound in the $t$-direction makes the convergence uniform for $t_1,t_2$ in compact sets.

We next estimate the cost of reaching the curve
$\gamma_\alpha$ from a point in a fixed compact box of logarithmic
coordinates. Represent an angular displacement by a bounded vector
modulo the period lattice. Under the same coordinate change as for
$\xi$, its longitudinal component is $O(\alpha)$ and the transverse
components are $O(1)$. Hence at fixed $(t,z)$ the angular torus
has diameter at most
\[
 C\sqrt{\alpha^2(U_\alpha)_{tt}+\tr (U_\alpha)_{zz}},
\]
by positivity of the Hessian and the triangle inequality applied to its two coordinate blocks. On a box $[t-h,t+h]\times[-1,1]^{n-1}$ the average of the expression under the square root is at most
$C(\alpha^2/h+\alpha)$. This follows by integrating the diagonal
second derivatives on coordinate segments and using the bounds
\eqref{eq:moments}. Choose a point in this box with the same upper bound. From any log point $(t,z)$ in a fixed compact box, move to the chosen point at fixed angles, rotate to zero angles, and move to $(t,0,0)$. The segment bounds show that the cost of these moves is at most
\[
 C_R\big(\sqrt h+\sqrt\alpha+\sqrt{\alpha^2/h+\alpha}\big)
\]
when $|t|+|z|\le R$. Taking $h=\sqrt\alpha$ proves that all points in a fixed compact log box are at distance $o(1)$ from the corresponding points of $\gamma_\alpha$.

Fix $\delta>0$. By tightness, choose a log box whose complement
has normalized volume smaller than the lower bound for a ball of
radius $\delta$ in Section~\ref{sec:heat}. The box is then
$\delta$-dense. Thus a fixed compact segment of $\gamma_\alpha$
is $(\delta+o(1))$-dense. It follows that
\[
 \sup_{x,x'\in\CP^n}
 \left|d_{g_\alpha}(x,x')-
 \big|\ell(p_\alpha(x))-\ell(p_\alpha(x'))\big|\right|
 \longrightarrow0.
\]
Indeed, on the segment this follows from \eqref{eq:centraldist}
and uniform convergence of $p_\alpha$ to $r(t)$. Approximate
arbitrary points by points on the segment and use the uniform
Lipschitz bound for $p_\alpha$ and uniform continuity of $\ell$,
then let $\delta\downarrow0$. Each map $\ell\circ p_\alpha$ is
onto $[0,C_n]$ and carries normalized volume to the image of
$\varrho(r)\dd r$ under $\ell$ by \eqref{eq:tent}. This proves
measured Gromov--Hausdorff convergence to \eqref{eq:introinterval}.
Every sequence $\alpha\downarrow0$ has such a subsequence with
the same limit, proving the assertion for the full family.

\section*{Use of AI}

The mathematical arguments in this paper and the manuscript itself are due to ChatGPT Astra 6.3 Pro. The authors' only contribution is the exposition of its work. We take full responsibility for the contents of this paper.

\end{document}